\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbb P}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\AX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Zp}{\Z_p}
\newcommand{\T}{\mathcal T}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Symb}{\operatorname{Symb}}
\newcommand{\BSymb}{\operatorname{BSymb}}
\newcommand{\parab}{\mathrm{par}}
\newcommand{\ee}{\mathrm e}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Integral descent at the cusps and local valuations of weight-four twists},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Integral descent and weight-four twists]{Integral descent at the cusps and local valuations of weight-four twists}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
For the multiplicative eta-products of weight four at levels \(5,6,8,9\) we determine the largest integers dividing the normalized values of even primitive twists at the rightmost critical point, for nontrivial conductors prime to the level. They are \(260,120,64,54\), respectively. Each local bound is attained at infinitely many prime conductors. We identify the ideal of differences of modular symbols of equal denominator with the content of a class on the modular curve with two distinguished cusps. The additional divisibility on passing from \(\Gamma_0(N)\) to \(\pm\Gamma_1(N)\) is the order of a restriction to the other cusps above infinity. At arbitrary level we bound the factor of increase \(m\) and show that the corresponding cohomology class on the diamond group has order \(\gcd(m,24)\). The bound is sharp under explicit hypotheses. Keeping all lifts of each marked cusp instead gives saturated restriction for a natural coefficient lattice. For other lattices we determine the finite obstruction. At every good prime \(p\ge5\) we determine the minimum \(p\)-adic valuation of the twists of each conductor \(p^r\). A parabolic element fixing \(1/2\) gives a unit branch after scaling in the ordinary case. In the nonordinary case a congruence between finite modular elements two levels apart determines the minimum. The congruence holds for integral symbols of even weight \(k\ge4\) when \(p>k-1\). In the two endpoint branches of our four forms, comparison with the signed construction of Gajek-Leonard and Lei gives vanishing signed \(\mu\)-invariants and \(\lambda\)-invariants \(0,2\). At level eight we also study a determinant of truncations. Under explicit height bounds we can prescribe its normalized limit simultaneously at varying primes by exponentially small perturbations. Every nonzero such perturbation has a natural boundary.
\end{abstract}
\maketitle

\section{The divisibility problem}
Write \(\eta_d=\eta(dz)\) for the Dedekind eta-function at \(dz\), and \(q=\exp(2\pi iz)\). Let \(f_N=\sum_{n\ge1}a_nq^n\) be one of the forms in Table~\ref{tab:main}. For an even primitive Dirichlet character \(\chi\) of conductor \(h>1\), prime to \(N\), put
\begin{equation}\label{eq:twist}
 \tau(\chi)=\sum_{a\bmod h}\chi(a)\ee^{2\pi ia/h},
 \qquad
 \T_N(\chi)=\frac{h^2\tau(\chi)L(f_N,\bar\chi,3)}{L(f_N,3)} .
\end{equation}
We ask for the largest positive integer \(D\) for which \(\T_N(\chi)/D\) always lies in the ring \(\Z[\chi]\) generated by the values of \(\chi\).

\begin{theorem}\label{thm:twist}
The optimal integers are the \(D_N\) of Table~\ref{tab:main}. For the primitive even quadratic character of conductor \(h_0\) one has \(\T_N(\chi_{h_0})=D_N\). Moreover, fix any prime \(\ell\) and any embedding of the algebraic numbers into \(\overline{\Q}_\ell\). There are infinitely many primes \(Q\nmid N\) for which some even character of conductor \(Q\) satisfies
\[
                  v_\ell(\T_N(\chi))=v_\ell(D_N).
\]
Here \(v_\ell(\ell)=1\). In particular the same integer is optimal if one uses only prime conductors outside a prescribed finite set.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Optimal divisors and the two contents of the period class.}\label{tab:main}
\begin{tabular}{clrrrrr}\toprule
\(N\)&\(f_N\)&\(B_N\)&\(C_N\)&\(m_N=C_N/B_N\)&\(D_N\)&\(h_0\)\\\midrule
5&\(\eta_1^4\eta_5^4\)&13&130&10&260&8\\
6&\((\eta_1\eta_2\eta_3\eta_6)^2\)&60&60&1&120&5\\
8&\(\eta_2^4\eta_4^4\)&16&32&2&64&5\\
9&\(\eta_3^8\)&9&27&3&54&5\\\bottomrule
\end{tabular}
\end{table}

The geometric question is why the common divisor can be larger than the modulus obtained from the Hecke eigenvalues. Let \(G=\Gamma_0(N)\), \(H=\pm\Gamma_1(N)\). For \(J=G,H\) we take the two cusp orbits of \(0,\infty\) under \(J\). We impose the parabolic condition only at those two cusps. The coefficient lattice is dual to the \(G\)-orbit lattice of the constant polynomial \(1\) in weight four. All group cohomology below retains the integral stabilizers, including at level five.

\begin{theorem}\label{thm:summary}
In the integral cohomology with these two cusp conditions, the normalized period class of \(f_N\) has content \(B_N\) for \(G\) and \(C_N\) for \(H\). One has
\[
 D_N=2C_N=m_N\gcd_{\substack{l\ {\rm odd\ prime}\\l\nmid N}}
                       (a_l-1-l^3).
\]
The primitive class for \(H\) has joint restriction of order \(m_N\) at the cusps above infinity. In the full parabolic lattices the restriction of the primitive class for \(G\) is primitive for \(H\).
\end{theorem}

For example, at level six the primitive class with the two cusp conditions has restrictions of orders \(4\) and \(3\) at \(1/2\) and \(1/3\). Imposing both conditions costs a factor of \(12\). In the full parabolic lattice the normalized class is \(5\) times a primitive vector. This accounts for the factorization \(120=2\cdot12\cdot5\). At level five the cover has degree two, but the content with just the two cusp conditions increases by ten. We will see why there is no conflict with transfer.

These computations raise two general questions. Can a cover introduce denominators in a primitive class if all cusp conditions are retained? How much can a content increase when some of the lifts are forgotten? Theorem~\ref{thm:descent} answers the first question in terms of the integral coefficient module. For the ordinary polynomial lattice and its dual, restriction on full parabolic cohomology is saturated in every positive even symmetric power. A single marked orbit with different coefficients can have a defect of arbitrarily large order, as Example~\ref{ex:sharp} shows.

For the second question, Theorem~\ref{thm:arith} gives an arithmetic bound \(M_N\) for the increase \(m\) in weight four. This bound is attained by the four forms and can be realized by partial symbols on a wider class of modular curves. The associated cocycle on the diamond group has values generating \(\Z/m\Z\), whereas its cohomology class has order exactly \(\gcd(m,24)\). In particular, the factor five at level five is invisible in that cohomology class.

The divisibility question at a prime dividing the conductor has a different answer. For \(p\ge5,\ p\nmid N\) and \(r\ge1\), Theorem~\ref{thm:minimum} gives the exact minimum valuation at \(p\) over all even primitive twists of conductor \(p^r\). At an ordinary prime a single nontrivial tame branch realizes the same minimum \(v_p(B_N)\) at every conductor. At a nonordinary prime the minimum varies with \(r\) and tends to \(3p/(p^2-1)\). The proof produces two compatible systems of finite modular elements modulo \(p\), one for each parity of the cyclotomic layer.

At level eight we compare a determinant of two truncated periods with the even branches. Several primes at which the determinant gains a digit have only unit branches. Theorem~\ref{thm:change} expresses the determinant ideal through a shifted ordinary series, with a shift depending on the truncations. Theorem~\ref{thm:crt} tests what this means as the prime varies. Under stated height bounds one can vary the full normalized determinant independently at the different primes, even while preserving the modular data and the height bounds at all multiples. Theorem~\ref{thm:rigidity} shows that every such nontrivial perturbation has a natural boundary at a specified radius. At a single multiplier, continuation through one point of the circle already forces equality of the limiting modules for all sufficiently large primes in the given set.

\subsection{Related work}
Boundary partial modular symbols and their relation to cohomology are developed by Bella\"iche and Dasgupta \cite[\S\S2.3--2.4]{BD}. Wiese \cite[\S5]{Wi} compares group and sheaf cohomology, including the contributions from elliptic stabilizers. Ling and Oesterl\'e \cite{LO} determine the kernel of the map on Jacobians induced by \(X_1(N)\to X_0(N)\). We study degree-one group cohomology with positive symmetric powers and integral conditions at a chosen set of cusps. Our restriction map retains all lifts in Section~\ref{sec:desc}, whereas Section~\ref{sec:cover} compares two specified orbits on each curve.

Heumann and Vatsal \cite{HV} compare special values of congruent cuspidal and Eisenstein eigenforms. Wiersema and Wuthrich \cite{WW} study integrality for twists of elliptic curves using periods and differences at cusps. A different denominator problem, for an Eisenstein cohomology class on \(\SL_2(\Z)\), is treated by Bekki and Sakamoto \cite{BS}. Here a cuspidal period gives a line in integral cohomology and the equal-denominator condition singles out the smaller congruence subgroup. We keep the torsion in the remaining cusp coinvariants.

For the ordinary measures we use the modular-symbol construction of Greenberg and Stevens \cite{GS}. The effects of Eisenstein congruences on Iwasawa invariants are studied in \cite{BP,PW}. Doyon and Lei \cite{DL} use boundary congruences for Mazur--Tate elements at nonordinary primes. The calculations in Section~\ref{sec:iw} use the scale of \eqref{eq:twist} and give the valuations of every even primitive twist of conductor \(p^r\), \(r\ge1\), in the six specified pairs \((N,p)\).

Pollack and Weston \cite{PWn} study Mazur--Tate elements in higher weight, including comparison with weight two. Gajek-Leonard and Lei \cite[Theorems~3.11, 3.14]{GL} relate the eventual Iwasawa invariants and twist valuations to signed \(p\)-adic \(L\)-functions. Their construction in \cite[Theorem~4.4]{GLc} also gives an asymptotic formula under an equality of signed \(\mu\)-invariants. The alternating sums in Section~\ref{sec:nord} are the same ones. Our calculation takes place in the finite group ring modulo \(p\). Theorem~\ref{thm:block} retains a whole block of coefficients, starts at the first two layers and requires only the integral polynomial moments and the Hecke relation. At the two endpoint indices the initial values give the minimum directly, without a signed \(\mu\)-hypothesis. In Proposition~\ref{prop:signed} we return to their finite matrix relation to compute the signed invariants themselves.

The level-eight calculation uses the hypergeometric truncation of Kilbourn \cite{Ki} and a Legendre product built from the sequence in \cite[\S9.9]{Be}. The comparison uses the finite determinant and a formal change of trace. The rigidity argument combines the P\'olya--Carlson dichotomy \cite{BGNS} with Deligne's bound \cite{De} and the three-term congruence at all heights. For comparison, Beukers, Houben and Straub \cite{BHS} study rational functions satisfying Gauss congruences. M\"uller \cite[Theorem~1.2]{Mu} classifies rational \(2\)-functions. Those congruences compare two successive terms. In our setting the recurrence has two characteristic roots of complex absolute value \(p^{3/2}\), which exclude the integral powers in the local analytic expansion.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm and 10mm]
\node[outside] (forms) {Eta-products and\\Hecke action};
\node[inside,right=of forms] (manin) {Period coordinates\\on rational edges};
\node[inside,right=of manin] (meas) {Polynomial moments\\and Hecke relations};
\node[inside,below=of forms] (paths) {Equal denominators\\and prime lifting};
\node[inside,below=of manin] (contents) {Two integral\\contents};
\node[result,below=of meas] (iw) {Local valuations\\at every layer};
\node[result,below=of paths] (twist) {Optimal twist\\divisors};
\node[result,below=of contents] (cusps) {Orders at the\\other cusps};
\node[result,below=of iw] (descent) {Integral descent\\on finite covers};
\draw[arr] (descent)--(cusps);
\draw[arr] (forms)--(manin);
\draw[arr] (manin)--(contents);
\draw[arr] (contents)--(cusps);
\draw[arr] (contents)--(twist.north east);
\draw[arr] (paths)--(twist);
\draw[arr] (manin)--(meas);
\draw[arr] (contents)--(iw);
\draw[arr] (meas)--(iw);
\end{tikzpicture}
\caption{The dashed box records classical input. Shaded boxes give conclusions. The cusp orders explain the change in content independently of the computation of the branch coefficients.}\label{fig:deps}
\end{figure}

\section{Integral symbols with two cusp conditions}\label{sec:boundary}
Let \(N>1\). Our conventions for quadratic polynomials give a direct comparison between the integral symbols and the restrictions to cusp stabilizers. Put
\[
 (P|\gamma)(z)=(cz+d)^2P\left(\frac{az+b}{cz+d}\right),
 \qquad
 \gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in G .
\]
This is a right action. The dual action is \((\gamma v)(P)=v(P|\gamma)\).

\subsection{The coefficient lattice}
Let \(L\) be the \(\Z\)-span of all \(1|\gamma\), \(\gamma\in G\), and put \(W=\Hom_\Z(L,\Z)\). Thus \(L\) is generated by the squares \((Nuz+v)^2\) with \((Nu,v)=1\). A basis is
\begin{equation}\label{eq:basis}
 \begin{cases}
 1,\ 2Nz,\ N^2z^2 & (N\ \text{odd}),\\
 1,\ 2Nz+N^2z^2,\ 2N^2z^2 &(N\ \text{even}).
 \end{cases}
\end{equation}
Indeed, \((u,v)=(1,\pm1)\) give the last two generators of the second line after taking integral combinations with \(1\). For even \(N\), \(v\) is odd and \(uv\equiv u^2\bmod 2\). For odd \(N\) the additional pair \((1,2)\) separates \(2Nz\) and \(N^2z^2\).

Write \(T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\), \(U=\left(\begin{smallmatrix}1&0\\N&1\end{smallmatrix}\right)\). Up to sign these generate the stabilizers of \(\infty\) and \(0\) in both \(G\) and \(H\). The fixed lines are
\[
 W^T=\Z\, [z^2]/N^2,\qquad W^U=\Z\,\ev_0 ,
\]
where \([z^2]\) takes the quadratic coefficient. Their direct sum is saturated in \(W\). In the dual coordinates of \eqref{eq:basis} the two generators are \((0,0,1),(1,0,0)\) for odd \(N\), and \((0,1,2),(1,0,0)\) for even \(N\).

\subsection{The integral quotient by boundary symbols}
For \(J=G,H\) put \(S_J=J0\cup J\infty\) and
\[
 K_J=\ker\left(H^1(J,W)\longrightarrow
                  H^1(J_0,W)\oplus H^1(J_\infty,W)\right).
\]
Here \(J_x\) is the stabilizer of \(x\). We work with the cohomology of the group, or equivalently the modular orbifold with this local system. We use the same lattice on the two curves. On passing to \(H\) we retain only the indicated two orbits of cusps.

A partial symbol is a \(J\)-equivariant additive function \(I(x,y)\in W\) on pairs in \(S_J\), with \(I(x,y)+I(y,z)=I(x,z)\). A boundary symbol has the form \(b(y)-b(x)\) with \(b:S_J\to W\) equivariant. The standard exact sequence of partial symbols \cite[(14)--(16)]{BD} gives
\begin{equation}\label{eq:class}
 \Symb_{J,S_J}(W)/\BSymb_{J,S_J}(W)
     \ \simeq\ K_J,\qquad I\longmapsto [\gamma\mapsto I(\gamma\infty,\infty)] .
\end{equation}
Indeed, apply equivariant Hom to the degree sequence for \(\Div(S_J)\) and use Shapiro's lemma on the two orbits. With this orientation a boundary yields the cocycle \((1-\gamma)b(\infty)\). The subgroup \(K_J\) is free of finite rank. To see torsion-freeness, a cocycle representing a torsion class is \((1-\gamma)v\) with \(v\in W_\Q\). Vanishing of its two restrictions puts \(v\) in
\((W+(W_\Q)^T)\cap(W+(W_\Q)^U)=W\)
by saturation. Finite generation follows from finite generation of \(J\).

For a nonzero element of a finite free abelian group, its \emph{content} is the largest positive integer dividing the element. We will compute this number by a single choice of boundary values.

\begin{lemma}\label{lem:normal}
Suppose \(I(0,\infty)\in W^T+W^U\). There is a unique boundary symbol \(E\) with the same value there. Set \(\Phi=I-E\), \(\xi(\gamma)=\Phi(\gamma\infty,\infty)\). For each \(n\ge1\) the class of \(I\) is divisible by \(n\) in \(K_J\) if and only if \(\xi(J)\subset nW\).
\end{lemma}
\begin{proof}
The boundary is specified by the independent values \(b(\infty)\in W^T\) and \(b(0)\in W^U\). If \(I=nI'+E'\) for a boundary \(E'\), then \(E'-E\) takes its value on \((0,\infty)\) in \(nW\). By saturation both defining values are in \(nW\), so \(\Phi\) is divisible by \(n\) as a symbol. Conversely
\(\Phi(\gamma0,\infty)=\Phi(\gamma\infty,\infty)\)
by equivariance and the normalization. Thus divisibility of the cocycle implies divisibility on all pairs in \(S_J\).
\end{proof}

\section{Integral descent with the cusp conditions fixed}\label{sec:desc}
We first keep every lift of each marked cusp. This separates the effect of a finite cover from the effect of deleting cusp conditions. The relevant lattice is determined by the rational subspaces fixed at the marked cusps.

\subsection{The coefficient lattice and local restriction}
Let \(\Delta\subset\Gamma\) be finite-index subgroups of \(\operatorname{PSL}_2(\Z)\), and let \(S\subset\PP^1(\Q)\) be a nonempty \(\Gamma\)-stable set. It is the same set for both groups. Write \(t_x\) for a generator of \(\Gamma_x\), so \(\Delta_x=\langle t_x^{r_x}\rangle\) with \(r_x>0\). Take a finite free left \(\Z\)-module \(M\) with \(\Gamma\)-action and set \(V=M\otimes\Q\). We assume
\begin{equation}\label{eq:transverse}
 t_x\text{ acts unipotently for }x\in S,\qquad
 V_x=V^{t_x},\qquad \bigcap_{x\in S}V_x=0.
\end{equation}
For \(J=\Gamma,\Delta\) let
\[
 K_J(M;S)=\ker\left(H^1(J,M)\longrightarrow
              \prod_{x\in J\backslash S} H^1(J_x,M)\right).
\]
In particular these are integral kernels. A restriction of finite nonzero order still violates the cusp condition. If a group in \(\SL_2(\Z)\) contains \(-I_2\) acting trivially on \(M\), its projection gives the same degree-one cohomology, also at the cusps, since \(\Hom(\{\pm I_2\},M)=0\).

\begin{lemma}\label{lem:norm}
For a unipotent action of \(t\) on a lattice \(M\) and \(r>0\), restriction
\[
 M/(1-t)M\longrightarrow M/(1-t^r)M,\qquad
          [a]\longmapsto [(1+t+\cdots+t^{r-1})a]
\]
is injective. Moreover \(V^t=V^{t^r}\).
\end{lemma}
\begin{proof}
The norm \(N_r=1+t+\cdots+t^{r-1}\) has only the eigenvalue \(r\). Cancel it over \(\Q\) in \(N_ra=(1-t^r)b=N_r(1-t)b\) for \(b\in M\). This gives \(a=(1-t)b\) with the same integral \(b\). The assertion about fixed vectors follows from the same factorization.
\end{proof}

Consider the lattice and finite module
\begin{equation}\label{eq:sharp}
 M^\sharp=\bigcap_{x\in S}(M+V_x)\ \subset V,\qquad A=M^\sharp/M .
\end{equation}
Indeed, finitely many \(V_x\) already have zero intersection. The map from \(V\) to the sum of the corresponding quotients \(V/V_x\) is injective, so the inverse image of the sum of the projected lattices is a lattice containing \(M^\sharp\). Also \(M^\sharp\) contains \(M\), is \(\Gamma\)-stable and by Lemma~\ref{lem:norm} is unchanged on the cover. For \(x\in S\), \(r\ge1\),
\begin{equation}\label{eq:sharpid}
 M^\sharp+V_x=M+V_x,\qquad
 (1-t_x^r)M^\sharp=(1-t_x^r)M,\qquad
 (M^\sharp)^\sharp=M^\sharp .
\end{equation}
Thus \(M^\sharp\) is the largest lattice containing \(M\) with the same images under each \(1-t_x\).

\subsection{An exact obstruction to saturated restriction}
Write \(F_J=K_J(M;S)/\mathrm{tors}\), and use \(\operatorname{res}\) for restriction from \(\Gamma\) to \(\Delta\). For a subgroup \(U\) of a lattice \(F\), its saturation is \(\operatorname{Sat}_F U=F\cap(U\otimes\Q)\).

\begin{theorem}\label{thm:descent}
Under \eqref{eq:transverse} there is a natural exact sequence
\begin{equation}\label{eq:compare}
 0\longrightarrow A^J\longrightarrow K_J(M;S)
 \longrightarrow K_J(M^\sharp;S)
 \xrightarrow{\theta_J} H^1(J,A).
\end{equation}
The image of \(A^J\) is exactly the torsion subgroup. Restriction on \(K_\Gamma(M^\sharp;S)\) is injective with saturated image in \(K_\Delta(M^\sharp;S)\). If \(\Delta\) is normal, this image equals the \(\Gamma/\Delta\)-invariants. For the original coefficients one has
\begin{equation}\label{eq:defect}
 \frac{\operatorname{Sat}_{F_\Delta}(\operatorname{res}F_\Gamma)}
      {\operatorname{res}F_\Gamma}
 \ \simeq\ \operatorname{im}\theta_\Gamma\ \cap\
       \ker\bigl(H^1(\Gamma,A)\longrightarrow H^1(\Delta,A)\bigr).
\end{equation}
In particular the exponent of \(A\) annihilates this quotient.
\end{theorem}
\begin{proof}
We have \(V^J=0\) by \eqref{eq:transverse} and Lemma~\ref{lem:norm}. Any torsion cocycle class is represented by \(g\mapsto(1-g)v\) for a unique \(v\in V\) once the cocycle is fixed. Its values are in \(M\) exactly when \(v\bmod M\) is \(J\)-invariant. The local conditions say \(v\in M+V_x\) for every \(x\in S\). Conversely a common denominator of such a \(v\) kills the resulting class. This proves the torsion assertion, and \eqref{eq:sharpid} implies that \(K_J(M^\sharp;S)\) is torsion-free. The map \(\theta_J\) reduces a cocycle modulo \(M\). If the reduction is a coboundary, lift its defining vector to \(M^\sharp\) and subtract the coboundary. The resulting \(M\)-valued cocycle satisfies the cusp conditions by \eqref{eq:sharpid}. This proves exactness.

Put \(M'=M^\sharp\). Transfer and torsion-freeness give injectivity for \(M'\). Suppose the restriction of a class represented by \(c\) is divisible by \(n>0\) in \(K_\Delta(M';S)\). After subtracting a coboundary on \(\Gamma\) we have \(c|_\Delta=nb\) as cocycles, where \(b\) is parabolic at every point of \(S\). For \(t=t_x\) and \(r=r_x\),
\[
 N_rc(t)=c(t^r)=n(1-t^r)u_x\quad (u_x\in M').
\]
By cancellation \(c(t_x)\in n(1-t_x)M'\). For \(g\in\Gamma\) apply this conclusion also at \(gx\), where \(gt_xg^{-1}\) is a generator up to inversion. The identity
\[
 c(gt_xg^{-1})=(1-gt_xg^{-1})c(g)+g c(t_x)
\]
gives \(c(g)\in nM'+V_{gx}\). Intersecting over \(x\in S\) and using \eqref{eq:sharpid} yields \(c(g)\in nM'\). Now \(c/n\) is integral and parabolic at all marked cusps, proving saturation. For normal \(\Delta\), corestriction of an invariant class restricts to the class times the index. Its local restrictions vanish by Lemma~\ref{lem:norm}. Saturation therefore gives integral descent of invariants.

By \eqref{eq:compare}, \(F_J=\ker\theta_J\) inside the group for \(M'\), with finite index. An element of \(F_\Delta\) in the rational span of \(\operatorname{res}F_\Gamma\) has a unique lift to \(K_\Gamma(M';S)\) by saturation. Applying \(\theta_\Gamma\) to this lift gives the right side of \eqref{eq:defect} by functoriality. Conversely any class on that side has a preimage whose restriction lies in \(F_\Delta\). The kernel of this construction is exactly \(\operatorname{res}F_\Gamma\).
\end{proof}

\begin{corollary}\label{cor:two}
Assume \(M^\sharp=M\) for \(S\). Let \(S'\subset S\) be \(\Delta\)-stable with \(K_\Delta(M;S')\) torsion-free. If \(u\) is primitive in \(K_\Gamma(M;S)\) and \(\operatorname{res}u=mv\) with \(m>0\) and \(v\) primitive in \(K_\Delta(M;S')\), the joint order of the restrictions of \(v\) at \(S\setminus S'\) is \(m\).
\end{corollary}
\begin{proof}
That order divides \(m\). If it equals \(e\), then \(ev\in K_\Delta(M;S)\) and \(\operatorname{res}u=(m/e)ev\). By Theorem~\ref{thm:descent} this restriction is primitive there.
\end{proof}

\subsection{Symmetric powers and a sharp example}
Let \(j>0\) be even. Use the action of Section~\ref{sec:boundary} with exponent \(j\) on \(\Z[z]_{\le j}\), passing to a left action by inversion, or use its integral dual. When \(S\) contains \(0,\infty\), the two fixed lines are spanned by the two extreme basis vectors in the monomial basis or its dual. Hence \(M^\sharp=M\). In particular restriction on full integral parabolic cohomology is saturated for these lattices at every level, including for noncongruence subgroups. No prime dividing the index or \(j!\) needs to be inverted.

There is a useful choice when only \(\Gamma\infty\) is marked. Let \(L_j\) be the integral span of all \(1|\gamma\), \(\gamma\in\Gamma\), and \(M=L_j^\vee\). This lattice has full rank by considering \((1+atz)^j\) for \(0\le t\le j\), where \(\left(\begin{smallmatrix}1&0\\a&1\end{smallmatrix}\right)\in\Gamma\), \(a>0\), and using the Vandermonde determinant. Every \(v\in M^\sharp\) takes integral values on \(1|\gamma\), since \(V_{\gamma^{-1}\infty}=\gamma^{-1}V_\infty\) annihilates \(1|\gamma\). The same observation gives \(\bigcap V_x=0\). Thus \(M^\sharp=M\) even for this single orbit.

\begin{example}\label{ex:sharp}
For the ordinary dual monomial lattice \(M=(\Z[z]_{\le j})^\vee\) and a single marked orbit, arbitrarily large defects in \eqref{eq:defect} occur. Let \(q\ge5\) be an integer, \(\Gamma\) the projective image of \(\Gamma_1(q)\), and \(S=\Gamma\infty\). Use the unique representative of each element in \(\Gamma_1(q)\). Put
\[
 \delta(\gamma)=c_\gamma/q\bmod q,\qquad
 \Delta=\ker\delta,\qquad e_j=[z^j].
\]
Matrix multiplication makes \(\delta\) a homomorphism onto \(\Z/q\Z\), as seen at \(U_q=\left(\begin{smallmatrix}1&0\\q&1\end{smallmatrix}\right)\). The primitive vector on \(V_{\gamma\infty}\) is \(\gamma e_j\), with coordinates \(c^{j-i}a^i\), \(0\le i\le j\), congruent to \(e_j\) modulo \(q\). Hence
\[
                   M^\sharp=M+\Z e_j/q,\qquad A\simeq\Z/q\Z
\]
with trivial action on \(A\). Indeed the congruence proves inclusion of \(e_j/q\). Conversely, at \(\infty\) one can write a candidate modulo \(M\) as \(t e_j\). At \(U_q\infty\) the final two coordinates of the fixed vector are \(q,1\), so \(qt\in\Z\). These two lines also have zero intersection.

The quotient in \eqref{eq:defect} is cyclic of order \(q\). Its right side is contained in \(\Hom(\Gamma/\Delta,A)\), and the generator \(\delta\) lies in \(\operatorname{im}\theta_\Gamma\). To see this, \(\Gamma\) has no elliptic elements by the trace condition modulo \(q\). The surface has distinct cusps \(0,\infty\). In its fundamental group presentation eliminate the loop around \(0\) by the single surface relation. The group is free with a basis containing the loop \(T\) at infinity, after choosing base paths and orientation. Assign value zero to \(T\) and arbitrary lifts in \(M^\sharp\) of \(\delta\) on the other generators. Freeness extends these values to a cocycle, and vanishing at \(T\) gives the required local condition on its orbit. This proves the claim. Here the defect reaches the exponent bound for every positive even \(j\).
\end{example}

\section{The change of content on the cover}\label{sec:cover}
The quotient \(G/H\) is \((\Z/N\Z)^\times/\{\pm1\}\) via the bottom right entry \(d_\gamma\). Denote its order by \(d_*\). Consider a symbol \(I\) for \(G\) satisfying the assumptions of Lemma~\ref{lem:normal}. Restrict it to \(S_H\). We assume that its class in \(K_G\) is nonzero and write
\[
 B=\cont_{K_G}[I],\qquad C=\cont_{K_H}[I|_{S_H}],\qquad m=C/B.
\]
Restriction followed by corestriction on group cohomology is multiplication by \(d_*\), so the second class is nonzero. Also \(B\mid C\). The chosen normalization works for both groups. In particular \(\xi(T)=\xi(U)=0\), and \(\xi(-I_2)=0\) since the weight is even.

\subsection{Symbols with a fixed denominator}
For \(\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\) let \(g(\gamma)=\xi(\gamma)(1)\). This is \(\Phi(b/d,\infty)(1)\). As \((b,d)\) varies over primitive pairs with \((d,N)=1\), the equation \(ad-Nub=1\) gives all the required completions. In particular \(d\ne0\). The cocycle identity gives
\begin{equation}\label{eq:increment}
 g(\gamma\delta)-g(\gamma)=\xi(\delta)((cz+d)^2).
\end{equation}

\begin{lemma}\label{lem:match}
If \(d_\gamma\equiv d_{\gamma'}\bmod N\), we can replace the two matrices by matrices with a common prime bottom right entry while preserving both values of \(g\). There are infinitely many such primes in one reduced arithmetic progression.
\end{lemma}
\begin{proof}
Right multiplication by \(U^t\) or \(T^t\) preserves the cocycle value. Use \(U^t\) to replace \(c\) by a nonzero \(c_1=c+Ndt\) with \(v_l(c_1)=v_l(N)\) for every prime \(l\mid N\). This avoids a single residue for \(t\) at each such \(l\). In the other matrix choose a nonzero \(c_2=c'+Nd't'\) avoiding all primes dividing \(c_1\) outside \(N\). A prime dividing \(d'\) is already excluded by primitivity. The Chinese remainder theorem therefore gives \(\gcd(c_1,c_2)=N\). Now
\[
 Q\equiv d\pmod{|c_1|},\qquad Q\equiv d'\pmod{|c_2|}
\]
define a reduced class modulo the least common multiple. Dirichlet's theorem gives infinitely many primes in it. Right multiplication by powers of \(T\) makes the two denominators equal to \(Q\).
\end{proof}

\begin{theorem}\label{thm:content}
The ideal of \(\Z\) generated by all \(g(\gamma)\) is \(B\Z\). The ideal generated by the differences \(g(\gamma)-g(\gamma')\) with \(d_\gamma=d_{\gamma'}>0\) is \(C\Z\). The second equality still holds on restricting the common denominator to primes outside any finite set.
\end{theorem}
\begin{proof}
In \eqref{eq:increment} the polynomials on the right generate \(L\) as \(\gamma\) varies. Taking \(\delta\in G\) gives the first equality by Lemma~\ref{lem:normal}. Taking \(\delta\in H\) gives \(C\Z\) from differences with denominators congruent up to sign modulo \(N\). Changing a sign has no effect on \(g\). Lemma~\ref{lem:match} finishes the proof.
\end{proof}

\begin{corollary}\label{cor:test}
For \(n>0\), \(n\mid C\) if and only if there is an even function \(\phi:(\Z/N\Z)^\times\to\Z/n\Z\), \(\phi(1)=0\), such that for every generator \(s\) of a fixed generating set of \(G\)
\[
 \xi(s)((Nuz+v)^2)\equiv\phi(vd_s)-\phi(v)\pmod n
              \quad\text{whenever }(Nu,v)=1.
\]
One may take \(u,v\) modulo \(M=\lcm(N,2n)\) with \((v,N)=(u,v,M)=1\). If \(N\) is odd or each \(\xi(s)(N^2z^2)\) is integral, \(M=\lcm(N,n)\) suffices.
\end{corollary}
\begin{proof}
Necessity follows from the proof of Theorem~\ref{thm:content}, taking \(\phi(d_\gamma)=g(\gamma)\bmod n\). Conversely \(g(\gamma)-\phi(d_\gamma)\) is invariant under right multiplication by each generator and hence by its inverse. To justify the finite reduction choose a representative \(v\ne0\) and vary \(u\) by multiples of \(M\) to avoid primes of \(v\) outside \(M\). For the congruence to depend only on the indicated residues, the coordinates in \eqref{eq:basis} must be well defined modulo \(n\). In the even case the last coordinate is \((u^2-uv)/2\). This accounts for the factor two. When the extra integrality holds the polynomial \(v^2\xi(s)(1)+uv\xi(s)(2Nz)+u^2\xi(s)(N^2z^2)\) has integral coefficients.
\end{proof}

\subsection{The missing cusps above infinity}
For a cusp \(x\) let \(\rho_x\) be restriction to its stabilizer. Let \(P_J=H^1_{\parab}(J,W)\) be the kernel of restriction at \emph{all} cusps. It is contained in \(K_J\). Put
\[
 u_G=[\xi/B]\in K_G,\qquad u_H=[\xi|_H/C]\in K_H .
\]
These are primitive by construction. In particular \(\operatorname{res} u_G=m u_H\).

\begin{theorem}\label{thm:orders}
The tuple of restrictions \((\rho_x u_H)_{x\in H\backslash G\infty}\) has order exactly \(m\). Assume in addition that \(u_G\) is parabolic over \(\Q\). For \(J=G,H\) let \(e_J\) be the least positive integer with \(e_Ju_J\in P_J\). Then \(e_H=m e_G\), and the restriction of \(e_Gu_G\) is primitive in \(P_H\).
\end{theorem}

\begin{proof}
Let \(\zeta=\xi/B\) and \(x=\gamma\infty\). The stabilizer of \(x\) in \(H\) is generated up to sign by \(t=\gamma T\gamma^{-1}\), since \(T\in H\) and \(H\) is normal. Its degree-one cohomology is \(W/(t-1)W\). The sign subgroup acts trivially and has no nonzero homomorphism to \(W\). As \(\zeta(T)=0\),
\[
           (\xi|_H/C)(t)=(1-t)\zeta(\gamma)/m.
\]
The local class is killed by \(m\). If \(k\) kills every such class, then \(k\zeta(\gamma)\in mW+W^t\) for every \(\gamma\), by multiplying the coinvariant equation by \(m\). Apply \(\gamma^{-1}\) and evaluate at \(1\). Since \(W^T\) vanishes on \(1\) and \(\gamma^{-1}\zeta(\gamma)=-\zeta(\gamma^{-1})\), we obtain
\[
                       m\mid k\, g(\gamma^{-1})/B .
\]
These quotients generate \(\Z\) by Theorem~\ref{thm:content}. Thus \(m\mid k\).

For a rationally parabolic class the tuple of integral restrictions has finite order. We have just shown \(m\mid e_H\), so the restrictions of \(m u_H\) have joint order \(e_H/m\). Each local class for \(u_G\) retains its order on any lift by Lemma~\ref{lem:norm}, so this same joint order is \(e_G\). Finally \(P_J\cap\Q u_J=\Z e_Ju_J\) inside \(K_J\otimes\Q\), since \(u_J\) is primitive in \(K_J\). This proves the last assertion.
\end{proof}

For the lattice \eqref{eq:basis} the two fixed lines at \(0,\infty\) span a saturated direct summand. Thus \(W^\sharp=W\) when the marked set contains both points. Corollary~\ref{cor:two} accounts for \(m\) by the omitted lifts of both marked cusps together. Theorem~\ref{thm:orders} shows that the lifts of infinity alone already detect \(m\). For example, the omitted lifts of zero at levels \(5,8,9\) have joint orders \(2,1,1\), respectively, by the computation in Section~\ref{sec:cusps}.

\section{A sharp arithmetic bound on the change of content}\label{sec:diamond}
Return to the quadratic lattice \(W\) in \eqref{eq:basis} and keep \(N>1\) arbitrary. We determine a bound for \(m=C/B\) purely from \(N\). Two integers enter the bound,
\[
 D=G/H,\qquad E=\exp D,\qquad
 c_N=\begin{cases}
       2N& N\text{ odd},\\
       N\gcd(4,N+2)& N\text{ even}.
      \end{cases}
\]
Here \(E=1\) for the trivial group. For \(n\ge1\) let \(R_n=\Z/n\Z\). When \(n\mid c_N\) and \(d\in D\), choose an odd integer representative and put \(\chi_2(d)=d^2\bmod n\).

\begin{lemma}\label{lem:line}
For every \(n\ge1\), evaluation at \(1\) embeds \(V_n=(W/nW)^H\) in \(R_n\). Its image is the subgroup killed by \(c_N\). For \(n\mid c_N\), the character \(\chi_2\) is well defined and gives the action of \(D\) under this identification.
\end{lemma}
\begin{proof}
Write \((x,y,z)\) for coordinates dual to \eqref{eq:basis}. When \(N\) is odd, invariance under \(U,T\) gives
\[
 y+z=2z=0,\qquad 2Nx=N^2x+Ny=0\quad\text{in }R_n.
\]
As \(Ny=y\) and \(N^2x=Nx\), the only candidates are \((x,Nx,Nx)\), \(2Nx=0\). When \(N\) is even, \(U\) acts by \((x+y,y+z,z)\). Thus \(y=z=0\), and \(T\) forces \(N(N+2)x=2N^2x=0\). These are equivalent to \(c_Nx=0\).

For the converse, use the action of \(\gamma=\left(\begin{smallmatrix}a&b\\Nu&d\end{smallmatrix}\right)\). In odd level, the image of \((x,Nx,Nx)\) has coordinates
\[
 ((d^2+Nu(d+u))x,\ Nx,\ Nx).
\]
Indeed \(ad-Nub=1\), so \(ad+Nub=1+2Nub\) is odd. The second coordinate is \((ad+Nub)Nx=Nx\) since \(2Nx=0\), and the third is \((b^2+ab+a^2)Nx=Nx\) since \((a,b)=1\). The first coordinate is \(d^2x\) for odd \(d\), and \((d+N)^2x\) for even \(d\), since then \(u\) is odd. In even level the image of \((x,0,0)\) is
\[
                  (d^2x,Nb(2d+Nb)x,2N^2b^2x)=(d^2x,0,0),
\]
using that \(d\) is odd. Squares of odd representatives of a fixed diamond agree modulo \(c_N\), by factoring the difference of squares. In particular all candidates are \(H\)-invariant.
\end{proof}

For primes \(\ell=2,3\), put \(r_\ell=v_\ell(24)\) and \(s_2=2,\ s_3=1\). Define \(M_N\) to be the largest divisor \(n\) of \(c_N\) satisfying the following conditions for each of these two primes, where \(b=v_\ell(n)\).
\begin{equation}\label{eq:bound}
 b\le v_\ell(E),\qquad b>r_\ell\ \Longrightarrow\ b\le v_\ell(N)-s_\ell.
\end{equation}
The conditions are independent at each prime and preserved by taking divisors. For primes at least five, \(M_N\) has exactly the valuation of \(N\).

\begin{theorem}\label{thm:arith}
For any normalized nonzero class as in Section~\ref{sec:cover}, the increase \(m\) divides \(M_N\). Evaluation at \(1\) identifies \(V_m\) with \(R_m\), and the reduced cocycle \(\xi/B\bmod m\) induces a cocycle \(\phi:D\to R_m\) with action \(\chi_2\). Its values generate \(R_m\), and
\begin{equation}\label{eq:order24}
                 \operatorname{ord}[\phi]=\gcd(m,24)
                 \quad\text{in }H^1(D,R_m).
\end{equation}
Conversely, if the projective image of \(G\) is torsion-free, has at least three cusps and has free rank at least three, every divisor \(n\mid M_N\) occurs as \(C/B\) for an integral partial symbol with \(I(0,\infty)=0\).
\end{theorem}
The converse concerns the full space of such symbols. It imposes neither a Hecke eigencondition nor parabolicity at additional cusps.

\begin{proof}
By Lemma~\ref{lem:normal} the reduction of \(\zeta=\xi/B\) vanishes on \(H\). Comparing the cocycle rule for \(h\gamma=\gamma(\gamma^{-1}h\gamma)\) shows that the values lie in \(V_m\). By Theorem~\ref{thm:content} the first coordinates generate \(R_m\). Lemma~\ref{lem:line} now gives \(m\mid c_N\) and the claimed action. In particular
\begin{equation}\label{eq:cross}
 \phi(de)=\phi(d)+\chi_2(d)\phi(e),\qquad
 (\chi_2(d)-1)\phi(e)=(\chi_2(e)-1)\phi(d).
\end{equation}

Fix \(\ell^b\Vert m\), \(b>0\), and work modulo \(\ell^b\). Choose \(d_0\) with \(\phi(d_0)\) a unit. The ideal generated by all \(\chi_2(d)-1\) is generated by \(\chi_2(d_0)-1\), by \eqref{eq:cross}. The ideal is \((24)\) in this ring. Indeed all odd units have square \(1\bmod 8\), and units at three have square \(1\bmod3\). The minimal valuations before truncation are attained by taking an odd representative congruent to \(3\bmod 8\) at two, \(5\bmod9\) at three, or \(2\bmod\ell\) at a larger prime, avoiding the other primes of \(N\) by the Chinese remainder theorem. If the modulus already kills the ideal, the lower bound suffices.

Again by \eqref{eq:cross}, \((\chi_2(d_0)-1)\phi\) is a coboundary. Conversely if \(k\phi\) is a coboundary, its value at \(d_0\) lies in \((24)\), so \(k\in(24)\) locally. This proves \eqref{eq:order24}.

Suppose now that \(\ell=2,3\). If \(d\) has order \(t\) and \(\phi(d)\) is a unit locally, then
\[
              0=\phi(d^t)=\phi(d)\sum_{i=0}^{t-1}d^{2i}\pmod{\ell^b}.
\]
The integer sum has valuation \(v_\ell(t)\), by the lifting-the-exponent formula since \(d^2\equiv1\bmod\ell^{r_\ell}\), including the immediate case \(d^2=1\). Applying this to \(d_0\) proves the first bound in \eqref{eq:bound}. When \(b>r_\ell\), set \(k=v_\ell(N)\). From \(m\mid c_N\) we have \(k\ge3\) at two and \(k\ge2\) at three. Choose \(d\) equal to \(5\bmod 2^k\) or \(4\bmod3^k\), respectively, and \(1\) at all other prime powers of \(N\), with an odd representative. Then \(v_\ell(d^2-1)=r_\ell\), so \eqref{eq:cross} forces \(\phi(d)\) to be a unit locally. The order of this diamond divides \(\ell^{k-s_\ell}\) by the same valuation formula, giving the second bound.

For the converse first construct a cocycle with generating values modulo \(n\). Work separately at each \(\ell^b\Vert n\). At primes at least five take \(d^2-1\), which attains a unit. At two and three for \(b\le r_\ell\) the action is trivial and \(D\) admits a cyclic quotient of order \(\ell^b\) by the structure theorem for finite abelian groups and \eqref{eq:bound}. Use the quotient homomorphism. If \(b>r_\ell\), take
\[
                       \phi_\ell(d)=\frac{d^2-1}{\ell^{r_\ell}}
                              \pmod{\ell^b}.
\]
This is well defined by \(b\le k-s_\ell\), since odd representatives agreeing up to sign modulo \(2^k\) have squares agreeing modulo \(2^{k+1}\). At three agreement modulo \(3^k\) suffices. This cocycle takes a unit at the diamond just constructed. Combine the components by the Chinese remainder theorem and use Lemma~\ref{lem:line} to inflate to a \(W/nW\)-valued cocycle on \(G\).

In the projective group one may take \(T,U\) in a free basis. Indeed the geodesic joining \(0\) to \(\infty\) is a Farey edge. Its distinct translates have disjoint interiors and its setwise stabilizer is trivial. Thus it projects to an embedded arc between distinct cusps. Using a base point on the arc, the peripheral loops along its two ends represent \(T,U\) up to orientation. Extend these paths to the customary surface presentation and eliminate the loop at a third cusp. This leaves the two specified generators in a free basis.

Assign zero to \(T,U\), and lift the prescribed residues freely on the other generators. All residues satisfy \(y=z\) in Lemma~\ref{lem:line}. At one additional generator adjust either lift by an integral multiple of \(n\) so that \(y-z=n\). The resulting integral cocycle \(\xi\) comes from a normalized partial symbol. Set \(b(\gamma x)=-\xi(\gamma)\) for \(x=0,\infty\) and \(I(x,y)=b(y)-b(x)\). This is well defined by vanishing on the two stabilizers, and the cocycle rule gives equivariance of differences. By Lemma~\ref{lem:normal}, \(B\mid n\), while the generating residues give \(\gcd(B,n)=1\). Thus \(B=1\). The reduction vanishes on \(H\), so \(n\mid C\). Conversely reduction modulo \(C\) takes values in \(V_C\), forcing \(C\mid y-z=n\) at the chosen generator.
\end{proof}

\begin{corollary}\label{cor:levels}
At the levels \(5,6,8,9\), the maximal possible increases \(M_N\) are \(10,1,2,3\), respectively. The periods of Table~\ref{tab:main} attain all four bounds.
\end{corollary}
\begin{proof}
The pairs \((c_N,E)\) are \((10,2),(24,1),(16,2),(18,3)\). Apply \eqref{eq:bound}. Attainment follows from the period calculation in Section~\ref{sec:forms}.
\end{proof}

For example, for \(N=2^k\) with \(k\ge3\) one obtains \(M_N=2^{k-2}\), and for \(N=3^k\) with \(k\ge2\) one obtains \(M_N=3^{k-1}\), by the unit group structure. In both families the projective group has no elliptic elements and has at least four cusps, as already holds at levels \(8,9\) by the order-two and order-three fixed point congruences and the cusp count. The converse of Theorem~\ref{thm:arith} applies throughout both families.

\section{Period coordinates for the four forms}\label{sec:forms}
We now compute the cocycles of the forms in Table~\ref{tab:main} using rational linear equations. The certificate uses no numerical period recognition.

\subsection{The period and the boundary value}
The four products are the weight-four entries of \cite[Table~1]{CD}. The eta-quotient criterion gives trivial character. The two exponent sums weighted by \(d\) and \(N/d\) are both \(24\), and the weighted product of indices is a square. The cusp orders are positive. The indices of \(G\) in \(\SL_2(\Z)\) are \(6,12,12,12\) and the numbers of cusps are \(2,4,4,4\). The valence formula leaves exactly one zero at each cusp and no others. The quotient of any cuspidal form of the same weight and level by \(f_N\) is consequently constant. In particular the products are normalized Hecke eigenforms.

For the rest of the paper set \(f=f_N\) and
\[
 A=\int_0^\infty f(iy)\,dy,\qquad
 [x,y](P)=A^{-1}\im\int_x^y P(z)f(z)\,dz,\qquad
 X(b,h)=[b/h,\infty](1).
\]
Here \(P\) has real coefficients and degree at most two. Cusp decay makes the integrals convergent. The eta transformation gives \(f(-1/(Nz))=N^2z^4 f(z)\). Thus by inversion and Mellin integration
\begin{equation}\label{eq:norm}
 A=\frac{2N}{(2\pi)^3}L(f,3)>0,\qquad
 [0,\infty](P)=P(0)-[z^2]P/N .
\end{equation}
The integrals at \(s=3\) are absolutely convergent term by term by the Ramanujan--Petersson bound. The middle coordinate vanishes because \(f(iy)\) is real. Reflection gives \(X(-b,h)=X(b,h)\), and translation gives periodicity in \(b\bmod h\).

Take \(I(x,y)=[x,y]\) on \(S_G\). Its rationality and integrality on \(L\) there will follow from the calculation below. The boundary values of Lemma~\ref{lem:normal} are \(b(\infty)=F=-[z^2]/N\) and \(b(0)=-\ev_0\). Both are integral on \(L\). Changing variables along \([\gamma0,\gamma\infty]\) yields
\begin{align}
 \xi(\gamma)(P)
    &=[\gamma\infty,\infty](P)+F(P|\gamma)-F(P)\notag\\
    &=[\gamma0,0](P)+P(0)-(P|\gamma)(0),\label{eq:xi}\\
 g(\gamma)&=X(b,d)-d^2.\notag
\end{align}
Consequently \(C\Z\) in Theorem~\ref{thm:content} is exactly the ideal of differences of the \(X(b,h)\) with fixed denominator, allowing all \(h\) prime to \(N\) and all invertible numerators.

\subsection{Exact edge relations}
For \(g_0=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\Z)\) let
\[
 M_{c,d}(P)=A^{-1}\im\int_0^{i\infty}P(z)(f|_4g_0)(z)\,dz .
\]
This depends only on the projective row \((c,d)\) modulo \(N\). The oriented edge \(g_0(0)\to g_0(\infty)\) contributes \(M_{c,d}(P|g_0)\). Continued fractions decompose any path into such edges. This is the usual Manin-symbol calculation with the polynomial action kept in the coordinates.

For \(v=(c,d)\), \(P=z^j\), \(j=0,1,2\), put \(S:z\mapsto-1/z\), \(R:z\mapsto-1/(z-1)\). Reflection, reversal of edges and the boundary of a triangle give
\[
 M_{-c,d}(P)=(-1)^j M_{c,d}(P),\qquad
 \sum_{g_0\in E}M_{vg_0}(P|g_0)=0
 \quad(E=\{1,S\},\{1,R,R^2\}).
\]
Add \(M_{0,1}=(1,0,-1/N)\). The last equations come from \(T_2\) or \(U_2\). For every representative edge \([x,y]\), substitution gives
\begin{align*}
 a_2[x,y](z^j)
   ={}&\sum_{t=0}^1[(x+t)/2,(y+t)/2]((2z-t)^j)\\
     &+\mathbf1_{2\nmid N}\,2^{2-j}[2x,2y](z^j).
\end{align*}
The coefficient of \(q^2\) is read from the product. The ranks before and after these equations, obtained by rational row reduction, are
\[
\begin{array}{c|rrrr}
N &5&6&8&9\\ \hline
a_2&-4&-2&0&0\\
\text{initial rank}&17&33&33&34\\
\text{final rank}&18&36&36&36\\
\text{unknowns}&18&36&36&36 .
\end{array}
\]
The actual integrals satisfy this system, so uniqueness proves rationality on all rational edges. In particular the class of \(\xi\) is parabolic over \(\Q\). Indeed at any cusp the cocycle from the symbol is a coboundary on the stabilizer, using the rational value of the path from that cusp to infinity.

\subsection{The two contents}
We give details of the finite computation, including a test using only generators of \(G\). Enumerate the left cosets \(Gg_0\) in breadth-first order from the identity, using right multiplication by \(S,T\) in that order. Keep the first representative \(r(v)\) for each projective row. Then
\[
                       s=r(v)k\,r(vk)^{-1},\qquad k=S,T ,
\]
generate \(G\), by cancellation along a word, with reversed edges for inverse letters. Equations \eqref{eq:xi} give
\[
 \xi(s)(z^j)=[a/c,\infty](z^j)
              -\frac{a^jc^{2-j}-\mathbf1_{j=2}}N,
 \qquad s=\begin{pmatrix}a&b\\c&d\end{pmatrix}.
\]
Table~\ref{tab:gens} lists all distinct nonzero triples
\begin{equation}\label{eq:triples}
 (A_0,A_1,A_2)=B_N^{-1}
            \big(\xi(s)(1),2N\xi(s)(z),N^2\xi(s)(z^2)\big).
\end{equation}
For a zero triple the last entry of \(s\) is \(\pm1\bmod N\). This calculation proves integrality on \(L\) and therefore on \(S_G\) by Lemma~\ref{lem:normal} and its proof. It also proves \(B=B_N\), since for each level some first coordinate is \(-1\).
\begin{table}[ht]
\centering
\caption{Cocycle values on generators, before changing to the even basis of \eqref{eq:basis}.}\label{tab:gens}
\begin{tabular}{ccl}\toprule
\(N\)&\(d_s\) up to sign& distinct triples\\\midrule
5&2&\((-1,5,-5)\)\\
6&1&\((-1,7,-12),\,(-1,5,-6)\)\\
8&3&\((-1,10,-24),\,(-1,6,-8),\,(-3,10,-8)\)\\
9&2&\((-1,9,-18)\)\\
9&4&\((-2,9,-9),\,(-2,27,-90)\)\\\bottomrule
\end{tabular}
\end{table}

Define the even function \(\phi_N\) on the units modulo \(N\) by \(\phi_N(1)=0\) and
\[
 \phi_5(2)=-1,\quad \phi_8(3)=-1,\quad
 \phi_9(2)=-1,\quad \phi_9(4)=-2 .
\]
Then
\begin{equation}\label{eq:maincong}
 X(b,h)\equiv h^2+B_N\phi_N(h)\pmod{C_N}
                       \qquad ((b,h)=(h,N)=1).
\end{equation}
To verify it apply Corollary~\ref{cor:test} to \(\xi/B_N\) modulo \(m_N\). The polynomial for a triple is \(A_0v^2+A_1uv+A_2u^2\). At level five the nonzero triple gives \(1\bmod2\) on primitive pairs and \(-v^2\bmod5\). The latter is \(-1\) at \(v\equiv\pm1\) and \(1\) at \(v\equiv\pm2\). These are precisely the increments of \(\phi_5\) modulo ten. At level eight all three polynomials are odd since \(v\) is odd. At level nine they give \(A_0\bmod3\), and \(\phi_9\bmod3\) is the additive character sending the class of \(2\) in the diamond group to \(-1\). At level six \(m_N=1\).

To see that \(C=C_N\), Table~\ref{tab:small} gives exact values at two small denominators, from the same edge equations. Entries use increasing \(1\le b\le h/2\) prime to \(h\). Each column of values contains a difference of absolute value \(C_N\). Equation \eqref{eq:maincong} and Theorem~\ref{thm:content} now give equality.
\begin{table}[ht]
\centering
\caption{Witnesses at two denominators.}\label{tab:small}
\begin{tabular}{crrr}\toprule
\(N\)&\(h_0\)&\(X(b,h_0)\)&\(X(b,7)\)\\\midrule
5&8&\(-79,51\)&\(-94,36,36\)\\
6&5&\(25,-35\)&\(49,-71,-11\)\\
8&5&\(-23,9\)&\(49,-47,-15\)\\
9&5&\(7,-20\)&\(-41,-14,40\)\\\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:hecke}
For every odd prime \(l\nmid N\),
\[
 a_l-1-l^3\equiv(l-1)B_N\phi_N(l)\pmod{2C_N}.
\]
The positive gcd of the left sides is \(2B_N\).
\end{proposition}
\begin{proof}
Apply the Hecke identity to \([0,\infty](1)\). It gives
\[
 a_l=l^2+\sum_{b=0}^{l-1}X(b,l),\qquad
 a_l-1-l^3=\sum_{b=1}^{l-1}(X(b,l)-l^2).
\]
Pairing \(b,-b\) gives the congruence by \eqref{eq:maincong}, hence divisibility by \(2B_N\). The values at \(l=3,5,3\) for \(N=5,6,8\), respectively, are \(-26,-120,-32\). For \(N=9\) the values at \(5,7\) are \(-126,-324\), of gcd \(18\).
\end{proof}

\section{The full parabolic lattices}\label{sec:cusps}
We next compute the price of imposing the remaining cusp conditions. If \(x\) is a cusp, let \(t_x\) generate its stabilizer up to sign. Write \(A_x\) for the action of \(t_x\) on \(W\) in the dual basis of \eqref{eq:basis}, and \(D_x=A_x-I_3\). For a rank-two integral matrix \(D\) let \(d_2(D)\) be the positive gcd of its two-rowed minors.

\begin{lemma}\label{lem:minor}
If \(\zeta\) represents an integral class which is rationally parabolic, its restriction at \(x\) has order
\begin{equation}\label{eq:minor}
                   \frac{d_2(D_x)}{d_2([D_x\mid\zeta(t_x)])}.
\end{equation}
\end{lemma}
\begin{proof}
The coinvariants are \(W/D_x W\). The matrix has rank two by conjugating over \(\Q\) to a nontrivial translation in the quadratic representation. Rational parabolicity implies that adjoining the column leaves the rational span unchanged. The two gcds are the indices of the respective column lattices in their common saturation by Smith normal form. Their ratio is the order of the added column in the quotient.
\end{proof}

For clarity, in coordinates dual to \(1,2Nz,N^2z^2\) the action of \(\gamma\) with \(c=Nu\) is
\[
 A(\gamma)=
 \begin{pmatrix}
 d^2&du&u^2\\
 2Nbd&ad+bc&2au\\
 N^2b^2&Nab&a^2
 \end{pmatrix}.
\]
For even \(N\) use \(R_0 A(\gamma)R_0^{-1}\) with \(R_0(x,y,z)=(x,y+z,2z)\). The same change applies to the triples of Table~\ref{tab:gens}. At \(x=1/c\) take \(g_c=\left(\begin{smallmatrix}1&0\\c&1\end{smallmatrix}\right)\) and \(t_x=g_cT^w g_c^{-1}\), where \(w=N/\gcd(N,c^2)\) in \(G\). The cusp representatives below, together with \(0,\infty\), are complete by the usual classification by denominators and numerator classes.

\begin{table}[ht]
\centering
\caption{Restrictions of \(\xi/B_N\) at the other cusps of \(G\). The pair in the fifth column is the numerator and denominator of \eqref{eq:minor}.}\label{tab:index}
\begin{tabular}{ccrcrr}\toprule
\(N\)& \(x\)&\(w\)& \(\xi(t_x)/B_N\)&minor gcds&order\\\midrule
6&\(1/2\)&3&\((-1,-11,-12)\)&\(8,2\)&4\\
6&\(1/3\)&2&\((-2,-13,-12)\)&\(9,3\)&3\\
8&\(1/2\)&2&\((-1,-14,-16)\)&\(1,1\)&1\\
8&\(1/4\)&1&\((-3,-18,-16)\)&\(4,4\)&1\\
9&\(1/3\)&1&\((-2,-9,-9)\)&\(2,1\)&2\\
9&\(-1/3\)&1&\((-1,9,-18)\)&\(2,1\)&2\\\bottomrule
\end{tabular}
\end{table}

For instance, at \(N=6\), \(x=1/2\), the matrix and its action give
\[
 t_x=\begin{pmatrix}-5&3\\-12&7\end{pmatrix},\qquad
 D_x=\begin{pmatrix}48&-14&9\\576&-162&103\\648&-180&114\end{pmatrix}.
\]
Adjoining the column \((-1,-11,-12)^t\) reduces the gcd from \(8\) to \(2\). The other rows are obtained by the same substitutions in \eqref{eq:xi} and \eqref{eq:minor}. At level five the two marked cusps exhaust the cusps of \(G\).

\begin{proof}[Proof of Theorem~\ref{thm:summary}]
The content calculation and Proposition~\ref{prop:hecke} give the numerical identity in the theorem since the entries in Table~\ref{tab:main} satisfy \(D_N=2C_N\). Theorem~\ref{thm:orders} gives the joint order above infinity. Taking least common multiples in Table~\ref{tab:index} gives \(e_G\) as follows.
\[
\begin{array}{c|rrrr}
N&5&6&8&9\\\hline
d_*&2&1&2&3\\
e_G&1&12&1&2\\
e_H&10&12&2&6\\
B_N/e_G=C_N/e_H&13&5&16&9/2
\end{array}
\]
The row for \(e_H\) and primitivity both follow from Theorem~\ref{thm:orders}.
\end{proof}

The final row is the scalar relating the normalized rational class to the primitive full parabolic vector on either curve. In particular, at level nine the normalized symbol is integral on the two cusp orbits, but its class fails the integral parabolic condition at \(1/3\) and \(-1/3\). Multiplication by two removes this obstruction. At level five the second cusp above infinity already detects the whole extra factor ten. For its generator \(\left(\begin{smallmatrix}11&4\\-25&-9\end{smallmatrix}\right)\) the two minors' gcds for \(\xi/C_N\) are \(50,5\).

\subsection{A finite calculation on the diamond group}
We specialize the distinction between the order of the restriction to the forgotten cusps and the order of the class in \eqref{eq:order24}. Write \(m=m_N\).

\begin{proposition}\label{prop:diamond}
For \(N=5,8,9\) the cocycle of Theorem~\ref{thm:arith} is \(\phi_N\bmod m\) and its class generates \(H^1(D,V_m)\), of order \(d_*\).
\end{proposition}
\begin{proof}
Equation \eqref{eq:maincong} gives the cocycle after evaluation at \(1\). By Lemma~\ref{lem:line}, at levels eight and nine the action is trivial, so the cocycle is a generating homomorphism between cyclic groups of the same order. At level five the generator acts by negation modulo ten. The class is the image of \(-1\) in \((\Z/10\Z)/2(\Z/10\Z)\), by the cocycle and coboundary formulas for an involution acting by negation.
\end{proof}

Thus at level five the component modulo five is a coboundary on the diamond group. Its value at the generating diamond still contributes to the congruence of individual symbols. The integral restriction at the other cusp over infinity detects this component as well as the factor two.

\section{Critical twists and prime conductors}\label{sec:prime}
We now pass from equal-denominator differences to character sums. For \(h>1\) prime to \(N\) and \((a,h)=1\), let
\[
 Y(a,h)=[a/h,\infty]((a-hz)^2),\qquad
 b\equiv-(Na)^{-1}\pmod h .
\]
One has \(X(a,h)=-NY(b,h)\). Choose \(e\) with \(eh-Nba=1\). Changing variables by \(\left(\begin{smallmatrix}e&a\\Nb&h\end{smallmatrix}\right)\) takes the integral defining \(X\) to the path from \(0\) to \(-h/(Nb)\) with polynomial \((Nbz+h)^2\). Inversion \(z=-1/(Nw)\) gives the path from infinity to \(b/h\) with polynomial \(N(hw-b)^2\).

Along \(z=a/h+iy\) the polynomial in \(Y\) is \(-h^2y^2\). Taking the imaginary part before twisting replaces the exponential at \(a/h\) by its cosine. The sum of these cosines against \(\chi(a)\) at frequency \(n\) is \(\tau(\chi)\bar\chi(n)\) by parity and primitivity. Termwise integration is justified by \(\sum|a_n|/n^3<\infty\). Equation \eqref{eq:norm} and the involution on invertible residues give
\begin{equation}\label{eq:critical}
 \T_N(\chi)=-N\sum_a\chi(a)Y(a,h)
           =\bar\chi(-N)\sum_b\bar\chi(b)X(b,h).
\end{equation}
Both sums are over the units modulo \(h\).

\begin{proof}[Proof of Theorem~\ref{thm:twist}]
The constant in \eqref{eq:maincong} disappears after summing. Pairing \(b\) with \(-b\) gives divisibility by \(2C_N\) in \(\Z[\chi]\), since a character as in the theorem has \(h>2\). At \(h_0\) the signs of the quadratic character on the two representatives of Table~\ref{tab:small} are \(+,-\). Including \(\bar\chi(-N)\) gives \(+D_N\) in each case.

Fix \(\ell\). Choose \(h=7\) unless \(\ell=3\), when we take \(h=h_0\). Choose two entries in the corresponding column differing by \(\pm C_N\). Complete their numerators to matrices with bottom right entry \(h\), and denote the bottom left entries by \(c,c'\). They are nonzero since \(h>1\). For every prime \(Q\equiv h\bmod\lcm(|c|,|c'|)\), right translation by powers of \(T\) preserves the difference at denominator \(Q\). Indeed the cocycle values are unchanged and the new denominator squares cancel in the difference of the two \(X\)-values.

We may impose \(\ell\nmid (Q-1)/2\) in a reduced progression. For \(\ell=2\) impose \(Q\equiv7\bmod4\). For \(\ell=3\) use \(Q\equiv h_0\equiv2\bmod3\). For \(\ell>3\), \(\ell\ne7\), take \(Q\equiv7\bmod\ell\). For \(\ell=7\), the integers \(c,c'\) are prime to seven, so take \(Q\equiv2\bmod7\). Dirichlet's theorem supplies infinitely many primes.

On \((\Z/Q\Z)^\times/\{\pm1\}\) use Fourier inversion on the function \(2X(b,Q)\). The group order is an \(\ell\)-adic unit. If every nontrivial unnormalized Fourier coefficient had valuation strictly above \(v_\ell(2C_N)\), every difference would satisfy the same strict inequality. This contradicts the chosen pair. By \eqref{eq:critical} these coefficients are the twists up to roots of unity.
\end{proof}

For example, at level six take \(h=7\), \(b=1,3\) and \(c=6,-12\), respectively. For every prime \(Q\equiv7\bmod12\) two symbols at denominator \(Q\) differ by \(60\). Since \((Q-1)/2\) is odd, some even twist at each such \(Q\) has valuation exactly three at two.

\subsection{A parabolic element for each odd denominator}
We next prescribe the denominator instead of choosing a progression of prime conductors. The resulting local estimate includes the primes dividing the denominator.

\begin{lemma}\label{lem:fixedh}
Let \(h>1\) be odd and prime to \(N\) in Table~\ref{tab:main}. There is a unit \(b\bmod h\) such that \((X(b,h)-h^2)/B_N\) is prime to \(h\).
\end{lemma}
\begin{proof}
If \(h\not\equiv\pm1\bmod N\), choose \(d\) with \(h\equiv\pm d\bmod N\) and \(1<d\le N/2\). Complete the bottom row \((N,d)\) to a matrix \(\gamma\in G\). The following values are obtained by evaluating \(X(b,d)-d^2\) at \(b\equiv-N^{-1}\bmod d\).
\[
\begin{array}{c|rrrr}
 (N,d)&(5,2)&(8,3)&(9,2)&(9,4)\\ \hline
 g(\gamma)/B_N&-1&-1&-1&-2 .
\end{array}
\]
Here translation on the left by a power of \(T\) only changes the numerator by a multiple of \(d\). A sign and translation on the right by a power of \(T\) make the denominator \(h\) without changing \(g\).

Suppose \(h\equiv-\varepsilon\bmod N\) with \(\varepsilon\in\{1,-1\}\). Put
\[
 t=2^{v_2(h+\varepsilon)}\,N/2^{v_2(N)},\qquad
 \gamma_t=\begin{pmatrix}t-1&t/2-1\\2t&t-1\end{pmatrix}.
\]
Then \(t\) is even, \(N\mid t\), \(\gcd(h,t)=1\) and \(h\equiv\varepsilon(t-1)\bmod 2t\). The signed matrix \(\varepsilon\gamma_t\) can therefore be translated on the right to denominator \(h\). We claim that
\begin{equation}\label{eq:parabolic}
              g(\gamma_t)=-t^2\,\frac{8+\mathbf1_{2\nmid N}-a_2}{N}.
\end{equation}
Indeed \(\delta=\gamma_t T^{-1}\) fixes \(1/2\). In the rational polynomial dual let \(W_*=[1/2,\infty]-F\), with \(F=-[z^2]/N\) as in \eqref{eq:xi}. Splitting the path at \(1/2\) gives \(\xi(\delta)=(1-\delta)W_*\). Thus
\[
 g(\gamma_t)=W_*\big(1-(t(2z-1)-1)^2\big)
                =-t^2 W_*\big((2z-1)^2\big),
\]
because reflection gives \(W_*(2z-1)=0\). Applying the Hecke identity at two to \([0,\infty](z^2)=-1/N\) gives
\[
 -a_2/N=-4/N+[1/2,\infty]\big((2z-1)^2\big)
                                 -\mathbf1_{2\nmid N}/N .
\]
This proves \eqref{eq:parabolic}. The four constants \((8+\mathbf1_{2\nmid N}-a_2)/(N B_N)\) are \(1/5,1/36,1/16,1/9\) in level order. The resulting quotient is therefore prime to \(h\).
\end{proof}

For the rest of the paper take \(p\ge5,\ p\nmid N\) and put \(e=v_p(B_N)\). Thus \(e=0\) except for \((N,p)=(5,13),(6,5)\), when \(e=1\). The common denominators of the edge coordinates of Section~\ref{sec:forms} are \(10,6,8,36\) in level order. In particular our periods of each monomial on rational edges are \(p\)-integral.

\begin{proposition}\label{prop:fixedh}
If \(h\) is as in Lemma~\ref{lem:fixedh} and \(p\mid h\), then
\[
 \min_{a} v_p(X(a,h))=\min_{a,b} v_p(X(a,h)-X(b,h))=e ,
\]
where the numerators are units modulo \(h\).
\end{proposition}
\begin{proof}
Equation \eqref{eq:maincong} gives the lower bounds, and the first minimum follows from Lemma~\ref{lem:fixedh}, since \(2v_p(h)>e\). Write \(x(a)=p^{-e}X(a,h)\bmod p\). For \(a/h=\gamma0\) with bottom right entry \(h\), the normalized symbol gives
\[
             [a/h,\infty](z)=\xi(\gamma)(z)+ah\in p^e\Zp .
\]
Indeed \(2Nz\) belongs to \(L\otimes\Zp\) by \eqref{eq:basis}. Expand \(Y(a,h)\) and apply the involution used in \eqref{eq:critical} to obtain
\begin{equation}\label{eq:reflectionmod}
                     x(-(Na)^{-1})=-Na^2x(a).
\end{equation}
A nonzero constant function cannot satisfy this relation since the units modulo \(h\) surject onto \(\F_p^\times\) and the squares there take at least two values. This proves the second minimum.
\end{proof}

\section{Ordinary branches and ramified twists}\label{sec:iw}
Assume \(p\nmid a_p\), and let \(\alpha\) be the unit root of \(x^2-a_px+p^3\). Fix a \(p\)-adic embedding for algebraic numbers and write \(\omega\) for the Teichm\"uller character.

\subsection{Masses and moments}
In the period normalization of \eqref{eq:norm}, the even ordinary measure on the units is
\begin{equation}\label{eq:mass}
 \nu(a+p^r\Zp)=\alpha^{-r}\left(X(a,p^r)
              -\frac{p^2}{\alpha}X(a,p^{r-1})\right),
 \qquad p\nmid a,\quad r\ge1.
\end{equation}
Here \(X(a,1)=1\). We recall the verification to fix the period and character conventions in the construction of \cite{GS}. For \(0\le j\le2\) write \(X_j(a,h)=[a/h,\infty]((a-hz)^j)\), so \(X_0=X\) and \(X_2=Y\). The Hecke relation and the substitution \(z=(w+t)/p\) give
\[
 \sum_{t=0}^{p-1}X_j(a+t p^r,p^{r+1})
            =a_p X_j(a,p^r)-p^2 X_j(a,p^{r-1}).
\]
Indeed the polynomial becomes \((a-p^rw)^j\) on each child. By periodicity in the numerator, replacing \(X\) by \(X_j\) in \eqref{eq:mass} gives an additive distribution since \(a_p-p^3/\alpha=\alpha\). The masses are integral. The expression for \(X_j\) differs from \(a^j\nu(a+p^r\Zp)\) by an element of \(p^r\Zp\) because nonconstant monomials contain a power of the denominator, and the second term carries \(p^2\). Refinement proves that it is the \(j\)-th moment on the disk. Proposition~\ref{prop:fixedh} and \(e\le1\) show that \(p^{-e}\nu\) is integral.

For \(i=0,2,\ldots,p-3\), put
\[
 t(x)=\frac{\log_p(x/\omega(x))}{\log_p(1+p)},\qquad
 F_i(T)=\int_{\Zp^\times}\omega(x)^i(1+T)^{t(x)}\,d\nu(x).
\]
The analytic invariants \(\mu_i,\lambda_i\) are the minimum coefficient valuation and the least index attaining it. These measures arise by restricting modular symbols to disks of units. The measures constructed from coefficient sums of second solutions in \cite{PG10} involve a different choice of masses. No identification of the two constructions is assumed.

\subsection{A unit branch at every ordinary prime}
Let \(x(a)=p^{-e}X(a,p)\bmod p\). Write \(c_i=\sum_{a=1}^{p-1}a^i x(a)\) for even \(i\) modulo \(p-1\). Equations \eqref{eq:reflectionmod} and the Hecke relation at zero give
\begin{equation}\label{eq:tame}
 c_0\equiv (a_p-1-p^2)/p^e\bmod p,\qquad
 c_{2-i}=-\frac{(-N)^i}{N}\,c_i.
\end{equation}
Thus if \(e=0\) and \(a_p\not\equiv1\bmod p\), both \(c_0,c_2\) are nonzero. A separate argument is needed when the first two constants vanish.

\begin{theorem}\label{thm:ordinaryall}
At every good ordinary prime \(p\ge5\) of any of the four forms, there is a nonzero even index \(i\bmod p-1\) with \(\mu_i=e,\ \lambda_i=0\). For this index all primitive even characters of conductor \(p^r\), \(r\ge1\), with \(\bar\chi|_{\mu_{p-1}}=\omega^i\) satisfy \(v_p(\T_N(\chi))=e\). This is the minimum over all such twists at each conductor, allowing the tame part to vary.
\end{theorem}
\begin{proof}
The vector \(x\) is even and nonconstant by Proposition~\ref{prop:fixedh}. Fourier inversion on \(\F_p^\times/\{\pm1\}\) gives a nontrivial index \(i\) with \(c_i\ne0\). By \eqref{eq:mass} the constant coefficient of \(p^{-e}F_i\) reduces to \(a_p^{-1}c_i\), so the series is a unit. Every evaluation at an argument of positive valuation, including zero, preserves this property. For a primitive character the correction term in \eqref{eq:mass} disappears by summation over lifts, giving
\begin{equation}\label{eq:interp}
                 \T_N(\chi)=\bar\chi(-N)\alpha^r
                                F_i\big(\bar\chi(1+p)-1\big)
\end{equation}
by \eqref{eq:critical}. The lower bound for the other characters follows from integrality of \(p^{-e}\nu\).
\end{proof}

\subsection{The first two coefficients for six ordinary pairs}
We now compute every even branch for the six pairs in Table~\ref{tab:iw}. Denote by \(c_{ij}\) the reduction modulo \(p\) of the \(j\)-th coefficient of \(p^{-e}F_i\). For \(j=0,1\) one obtains
\begin{equation}\label{eq:two}
 c_{ij}\equiv a_p^{-2}\!
 \sum_{\substack{1\le a<p^2\\p\nmid a}}a^i
          \binom{(1-a^{p-1})/p}{j}\frac{X(a,p^2)}{p^e}\pmod p .
\end{equation}
Indeed \(t(a)\equiv(1-a^{p-1})/p\bmod p\) by raising to \(p-1\) modulo \(p^2\). The correction in \eqref{eq:mass} vanishes after dividing and reducing.

\begin{table}[ht]
\centering
\caption{The first nonzero reduced coefficients. The constants are in increasing order of the even branch index \(i\).}\label{tab:iw}
\begin{tabular}{rrrrll}\toprule
\(N\)&\(p\)&\(a_p\)&\(e\)&\(c_{i0}\)&\(i\mapsto c_{i1}\) if \(c_{i0}=0\)\\\midrule
5&13&\(-38\)&1&\(10,11,4,10,2,7\)& ---\\
6&5&6&1&\(1,4\)& ---\\
8&7&24&0&\(3,4,0\)&\(4\mapsto6\)\\
9&7&20&0&\(2,6,0\)&\(4\mapsto4\)\\
5&11&32&0&\(2,4,2,0,3\)&\(6\mapsto9\)\\
6&11&12&0&\(0,0,4,2,5\)&\(0\mapsto4,\ 2\mapsto8\)\\\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:tower}
For the twenty-four branches of Table~\ref{tab:iw}, \(\mu_i=e\) and \(\lambda_i=\mathbf1_{c_{i0}=0}\). If \(\chi\) is even primitive of conductor \(p^r\) and \(\bar\chi\) restricts to \(\omega^i\) on the roots of unity of order dividing \(p-1\), then
\[
 v_p(\T_N(\chi))=e+\frac{\lambda_i}{p^{r-2}(p-1)}
                       \qquad(r\ge2).
\]
When \(\lambda_i=0\), the valuation is \(e\) also for \(r=1\).
\end{theorem}
\begin{proof}
Substitution of the edge coordinates into \eqref{eq:two} gives Table~\ref{tab:iw}. In each branch the constant or linear coefficient is a unit after division by \(p^e\). This proves the assertion on invariants. With \(\zeta=\bar\chi(1+p)\), equation \eqref{eq:interp} gives
\[
                \T_N(\chi)=\bar\chi(-N)\alpha^r F_i(\zeta-1).
\]
When \(r\ge2\), \(\zeta\) has order \(p^{r-1}\), so \(v_p(\zeta-1)=1/(p^{r-2}(p-1))<1\). The term of index \(\lambda_i\le1\) has strictly smaller valuation than all other terms in \(p^{-e} F_i(\zeta-1)\). If \(r=1\) and \(\lambda_i=0\), evaluate at zero.
\end{proof}

At level five every even primitive twist of conductor \(13^r\) has valuation exactly one at \(13\). The congruence
\[
 f_5\equiv\frac{E_4(z)-E_4(5z)}{240}\pmod {13},
 \qquad E_4(z)=1+240\sum_{n\ge1}\sigma_3(n)q^n ,
\]
follows from the Sturm bound two, since the differences in degrees \(0,1,2\) are \(0,0,-13\). The proof of divisibility of the measure used the stronger information on individual symbols. The period matters here. Dividing \(\nu\) by \(p\) in the first two rows changes \(\mu_i\) to zero. Pollack and Wake \cite[Theorem~1.3]{PW} consider, under additional hypotheses, the case \(N\equiv1\bmod p\). Here \(5^2\equiv-1\bmod13\). Our calculation concerns these analytic measures and makes no assertion on the choice of lattice in a Selmer group.

\subsection{The five simple zeros}
We give the ordinary functional equation in the present coordinates. Indices are taken modulo \(p-1\).
\begin{lemma}\label{lem:fe}
One has
\[
 F_{2-i}\left(\frac{(1+p)^2}{1+T}-1\right)
       =-\frac{\omega(-N)^i}{N}(1+T)^{t(-N)} F_i(T).
\]
\end{lemma}
\begin{proof}
Let \(\psi\) be even primitive of conductor \(p^r\), \(r\ge2\), with tame part \(\omega^i\). Put \(T=\psi(1+p)-1\). The left side is the moment of \(\psi^{-1}(x)x^2\). The moment formula and primitivity give \(\alpha^{-r}\sum_a\psi^{-1}(a)Y(a,p^r)\). Substituting \(Y(a,p^r)=-X(b,p^r)/N\) with \(b=-(Na)^{-1}\) gives \(-\psi(-N)F_i(T)/N\). Both sides are integral power series, since the argument on the left has constant in \(p\Zp\). The identity follows from Weierstrass preparation, as a nonzero integral power series has only finitely many zeros in the open unit disk.
\end{proof}

\begin{corollary}
Each of the five branches with \(\lambda_i=1\) has a unique simple zero in the open unit disk. For \((N,p,i)=(8,7,4),(9,7,4),(5,11,6)\) it is \(T=p\). For \((N,p)=(6,11)\) the zeros in branches \(0,2\) are \(88,55\bmod121\), respectively.
\end{corollary}
\begin{proof}
Weierstrass preparation gives the first assertion. In the three self-paired branches \(i-1=(p-1)/2\) and \(\omega(-N)^{i-1}=-1\). The involution of Lemma~\ref{lem:fe} fixes \(p\) and its multiplier there is \(\omega(-N)^{i-1}\). In level six use \(\omega(a)\equiv a^{11}\bmod121\). The two constants from \eqref{eq:mass} are
\[
 F_i(0)\equiv a_{11}^{-1}\sum_{a=1}^{10}a^{11i}X(a,11)
          \equiv 11,\ 44 \pmod{121}
\]
in the specified order. Each root belongs to \(11\Z_{11}\), so division of the negative constant by the linear coefficient modulo \(11\) determines it modulo \(121\). Using \(4,8\) gives the stated residues.
\end{proof}

\begin{corollary}
For every nontrivial even character of conductor \(p\) in the six pairs of Table~\ref{tab:iw}, with \(\bar\chi=\omega^i\), one has
\[
                        v_p(\T_N(\chi))=e+\lambda_i.
\]
\end{corollary}
\begin{proof}
The unit case after scaling is in Theorem~\ref{thm:tower}. For \(\lambda_i=1\), all five simple zeros have valuation exactly one. Hence \(p^{-e}F_i(0)\) has valuation one by the factorization into a distinguished linear polynomial and a unit. Apply \eqref{eq:critical} and \eqref{eq:mass} at \(r=1\). The branch \(i=0\) contributes no nontrivial character at this conductor.
\end{proof}

\section{A two-level congruence at nonordinary primes}\label{sec:nord}
At a nonordinary prime, summing the child masses modulo \(p\) gives zero in the group ring. Keeping the polynomial coordinates recovers the first nonvanishing block of coefficients two levels apart. We give the calculation in every even weight in its range of validity.

\subsection{The group ring and the moments}
Let \(w\) be a positive even integer and \(p>w+1\) a prime. Take a cuspidal eigenform \(f\) of weight \(w+2\), trivial character and level prime to \(p\), with \(a_p\in p\Zp\). Fix a normalized modular symbol denoted by \([x,y](P)\) for polynomials of degree at most \(w\), with all monomial coordinates in \(\Zp\). We require the usual polynomial transformation law and the Hecke identity with eigenvalue \(a_p\). These are the only properties used. For \(0\le j\le w\) write
\[
 M_j(a,h)=[a/h,\infty](z^j),\qquad
 X_j(a,h)=[a/h,\infty]\big((a-hz)^j\big),\quad X=X_0.
\]
The latter symbols are periodic in \(a\bmod h\). Let \(r\ge1\). Identify the group of principal units modulo \(p^r\) with the cyclic group generated by \(1+p\) and write its generator as \(1+T\). Define the finite modular elements
\[
 \Theta_{r,i}=\sum_{\substack{a\bmod p^r\\p\nmid a}}
      \omega(a)^i X(a,p^r)(1+T)^{t(a)}
 \ \in\ \Zp[T]/\big((1+T)^{p^{r-1}}-1\big).
\]
Here \(t(a)\) is taken modulo \(p^{r-1}\). Write \(\bar\Theta_{r,i}\) for reduction in \(\F_p[T]/T^{p^{r-1}}\), and \(\lambda_{r,i}\) for its order in \(T\), with value \(+\infty\) when the reduction vanishes. We use \(r\) for the conductor exponent, so the cyclotomic layer has index \(r-1\). The notation \(\lambda_{r,i}\) gives the usual finite Iwasawa \(\lambda\)-invariant when the finite \(\mu\)-invariant is zero.

\begin{theorem}\label{thm:block}
For every tame index \(0\le i\le p-2\) and every \(r\ge3\), put \(B=p^{r-3}\), \(L=(w+1)(p-1)B\). Then
\begin{equation}\label{eq:block}
        \bar\Theta_{r,i}\equiv -T^L\bar\Theta_{r-2,i}
                                        \pmod{T^{L+B}} .
\end{equation}
At \(r=2\) the reduction is divisible by \(T^w\), with
\begin{equation}\label{eq:initialblock}
  [T^w]\bar\Theta_{2,i}=
  \begin{cases}
    \binom wi M_i(0,1)/w! & 0\le i\le w,\\
    0 & i>w .
  \end{cases}
\end{equation}
In particular, whenever \(\bar\Theta_{r-2,i}\ne0\), one has \(\lambda_{r,i}=L+\lambda_{r-2,i}\).
\end{theorem}
\begin{proof}
Let \(r\ge2\), \(a\) a unit modulo \(p^{r-1}\), \(b=a+t p^{r-1}\) with \(0\le t<p\). Substitution in the Hecke formula as for \eqref{eq:mass} gives
\[
 \sum_{t=0}^{p-1}X_j(b,p^r)=
             a_p X_j(a,p^{r-1})-p^w X_j(a,p^{r-2}).
\]
Take the binomial combination of these identities which replaces \(b-p^rz\) by \(b-a-p^rz\) on the left. Divide by \(p^{(r-1)j}\). On the left the polynomial is now \((t-pz)^j\), while the right side is
\[
             (-1)^j\big(a_p M_j(a,p^{r-1})-p^{w-j}M_j(a,p^{r-2})\big).
\]
The integrality assumption therefore gives
\begin{equation}\label{eq:child}
 \sum_{t=0}^{p-1} t^j X(a+t p^{r-1},p^r)
 \equiv
 \begin{cases}
    0 & j<w,\\
    -M_w(a,p^{r-2}) & j=w
 \end{cases}
 \pmod p .
\end{equation}

Put \(K=p^{r-2}\). Since \(t(b)-t(a)\equiv Kt/a\bmod p^{r-1}\), the principal unit factor of this lift relative to \(a\) is \((1+T^K)^{t/a}\) in characteristic \(p\), with exponent taken modulo \(p\). The coefficient of \(T^{jK}\) in this factor is a polynomial in the lift index \(t\) of degree \(j\) and leading coefficient \(a^{-j}/j!\) for \(0\le j\le w\). Thus
\begin{equation}\label{eq:oneblock}
 \bar\Theta_{r,i}\equiv
 -\frac{T^{wK}}{w!}
 \sum_{a\bmod p^{r-1}}^{*} a^{i-w}(1+T)^{t(a)} M_w(a,p^{r-2})
                       \pmod{T^{(w+1)K}},
\end{equation}
The star selects units. At \(r=2\) we have
\(M_w(a,1)=\sum_{j=0}^w\binom wj a^{w-j} M_j(0,1)\).
The sum of powers of \(a\) in \(\F_p^\times\) now gives \eqref{eq:initialblock}.

For \(r\ge3\), put \(a=a_0+u p^{r-2}\), where \(a_0\) is a fixed lift of a unit modulo \(p^{r-2}\) and \(0\le u<p\). Translation gives
\[
 M_w(a,p^{r-2})=\sum_{j=0}^w\binom wj u^{w-j} M_j(a_0,p^{r-2}).
\]
The new principal unit factor is \((1+T^B)^{u/a_0}\) modulo \(T^K\). In the sum over \(u\), the coefficient at \(T^{jB}\) vanishes for \(j<p-1-w\), because all powers of \(u\) have degree below \(p-1\). At \(j=p-1-w\) the sum is
\[
 -\frac{a_0^{-(p-1-w)}}{(p-1-w)!}\,X(a_0,p^{r-2}).
\]
Multiplying by the prefactors in \eqref{eq:oneblock} leaves the tame power \(a_0^i\), with scalar \(1/(w!(p-1-w)!)=-1\) in \(\F_p\) by Wilson's theorem and evenness of \(w\). The shift is \(wK+(p-1-w)B=L\), and \(L+B\le(w+1)K\). This proves \eqref{eq:block}.
\end{proof}

\subsection{Two compatible systems over the residue field}
Set \(q_0=q_1=0\) and \(q_n=(p-1)p^{n-2}+q_{n-2}\) for \(n\ge2\). Thus \(q_n\) is the alternating sum used for Mazur--Tate elements in \cite{PWn,GL,GLc}. Write \(P_n=p^n-(w+1)q_n\). The following inverse limits use the integral symbol already specified.

\begin{corollary}\label{cor:limits}
There exist unique \(G_{0,i},G_{1,i}\in\F_p[[T]]\) such that for \(n\ge0\),
\begin{equation}\label{eq:limits}
 \bar\Theta_{n+1,i}=
     (-1)^{\lfloor n/2\rfloor} T^{(w+1)q_n} G_{n\bmod2,i}
                          \pmod{T^{p^n}} .
\end{equation}
One has \(T^w\mid G_{1,i}\). These are residual power series. No identification with a particular pair of analytic signed \(L\)-functions is assumed.
\end{corollary}
\begin{proof}
Since \(q_n\le p^{n-1}\) for \(n\ge1\) and \(w+1<p\), the integers \(P_n\) are positive and tend to infinity. By induction \eqref{eq:block} gives divisibility by the indicated power of \(T\). After removing this power and the sign, it gives compatibility modulo \(T^{P_{n-2}}\). The precisions increase along each parity, since \(P_n-P_{n-2}=(p-1)(p-w)p^{n-2}>0\). Taking the two limits proves the statement, with the divisibility from \eqref{eq:initialblock}.
\end{proof}

If \(M_0(0,1)\) and \(M_w(0,1)\) are units, then \(G_{0,i}\) is a unit and \(G_{1,i}\) has order exactly \(w\) for \(i=0,w\). Indeed, at \(r=1\) the two corresponding reductions are
\[
       \bar\Theta_{1,0}=-M_0(0,1),\qquad
       \bar\Theta_{1,w}=-M_w(0,1).
\]
Apply the Hecke identity at \(0\) with the polynomials \(1,z^w\), remove the term at numerator zero and use \(X_w(a,p)\equiv a^w X(a,p)\bmod p\). The second initial value for each index follows from \eqref{eq:initialblock}.

\subsection{Optimal local valuations at every good prime}
For our four forms \(w=2\) and \((M_0(0,1),M_2(0,1))=(1,-1/N)\). Both are units. The endpoint calculation yields an exact twist formula even at primes with nonzero \(a_p\) divisible by \(p\).

\begin{theorem}\label{thm:minimum}
For \(p\ge5,\ p\nmid N,\ r\ge1\), let \(m_{N,p,r}\) be the minimum of \(v_p(\T_N(\chi))\) over even primitive characters of conductor \(p^r\). Put
\[
                       l_r=3q_{r-1}+2\mathbf1_{2\mid r}.
\]
Then
\begin{equation}\label{eq:minimum}
 m_{N,p,r}=
 \begin{cases}
   v_p(B_N)&p\nmid a_p,\\
   l_r/\varphi(p^{r-1})&p\mid a_p .
 \end{cases}
\end{equation}
In the second case every such character with \(\bar\chi|_{\mu_{p-1}}\) equal to \(1\) or \(\omega^2\) attains the minimum whenever that character exists. The minimum tends to \(3p/(p^2-1)\) as \(r\to\infty\) in this case.
\end{theorem}
\begin{proof}
The ordinary case is Theorem~\ref{thm:ordinaryall}. In the nonordinary case \eqref{eq:limits} gives \(\lambda_{r,i}\ge l_r\), with equality for \(i=0,2\). At \(r=1\) the character with \(\bar\chi=\omega^2\) is nontrivial and attains zero. For \(r\ge2\), the recursion \(l_r=3(p-1)p^{r-3}+l_{r-2}\) for \(r\ge3\), with \(l_1=0,l_2=2\), gives \(l_r<\varphi(p^{r-1})\). This follows at \(r=3\) directly, and thereafter from \(3p+1<p^2\).

Evaluate the integral representative of degree \(<p^{r-1}\) of \(\Theta_{r,i}\) at \(\bar\chi(1+p)-1\) with \(i\) the tame exponent of \(\bar\chi\). By \eqref{eq:critical} this gives the twist up to a unit. The argument has valuation \(1/\varphi(p^{r-1})\). Coefficients below degree \(l_r\) are divisible by \(p\), hence all terms have valuation at least the claimed minimum. At an endpoint index, the term of degree \(l_r\) alone has that valuation. Finally \(q_n/p^n\to1/(p+1)\), proving the limit.
\end{proof}

At level nine this applies to every prime \(p\ge5\) with \(p\equiv2\bmod3\), since the support of \(\eta(3z)^8\) gives \(a_p=0\). At level eight and \(p=11\), one has \(a_{11}=-44\). Here the initial reductions determine all five even branches. In increasing order of indices \(0,2,4,6,8\), the pairs (order, leading coefficient) are
\[
\begin{array}{c|ccccc}
 r=1&(0,10)&(0,7)&(0,9)&(0,4)&(0,1)\\
 r=2&(2,6)&(2,2)&(3,5)&(4,5)&(3,8).
\end{array}
\]
They follow by summing the edge coordinates at denominators \(11,121\). By \eqref{eq:block} the valuations for every primitive twist of conductor \(11^r\), \(r\ge2\), are obtained by dividing
\[
             3q_{r-1}+(0,0,0,0,0)\quad(r\text{ odd}),\qquad
             3q_{r-1}+(2,2,3,4,3)\quad(r\text{ even})
\]
componentwise by \(\varphi(11^{r-1})\), adding the scalar to each entry. The same strict bound on the orders holds, starting with \(4<10\).

\subsection{Signed invariants in the cohomological normalization}
We now compare the preceding finite calculation with the specific signed construction of Gajek-Leonard and Lei \cite{GLc}. This step uses their matrix factorization. The two-level congruence and Theorem~\ref{thm:minimum} were proved independently of it. Denote their signed power series on the even component \(\omega^i\) by \(L_i^\sharp,L_i^\flat\), respectively, and use \(1+p\) as generator.

\begin{proposition}\label{prop:signed}
For the four forms at a good nonordinary \(p\ge5\) these signed series have integral coefficients with the cohomological period. With \(\operatorname{ord}_T 0=+\infty\),
\[
 \operatorname{ord}_T\overline{L_i^\sharp}=\operatorname{ord}_T G_{0,i},
 \qquad
 \operatorname{ord}_T\overline{L_i^\flat}=\operatorname{ord}_T G_{1,i}.
\]
In particular, for \(i=0,2\) both signed \(\mu\)-invariants vanish and
\((\lambda^\sharp,\lambda^\flat)=(0,2)\).
For \((N,p)=(8,11)\) both signed \(\mu\)-invariants vanish for all five even indices. The sharp \(\lambda\)-invariants all vanish and the flat ones are \(2,2,3,4,3\) in increasing order of the indices.
\end{proposition}
\begin{proof}
The four forms are new, since the weight-four cusp spaces at the proper divisor levels are zero by the valence bound. The two roots are distinct since \(4p^3\) is not a rational square. For the even symbol the polynomial
\[
              \sum_{j=0}^2\binom2j [x,y](z^j) X^jY^{2-j}
\]
is integral at \(p\) on every divisor and has a unit coefficient on \((0,\infty)\). Hence our normalization agrees up to a unit with the cohomological normalization of \cite[\S3]{GLc}. Indeed the even projection of \(2\pi i\int f(z)(zX+Y)^2\,dz\) takes the imaginary parts of the monomial integrals up to a common scalar, by reflection. In Definitions~3.1--3.2 there the coefficient at \(X^0Y^2\) uses the path from \(-a/p^{n+1}\) to infinity. This has the same constant moment as the path from \(a/p^{n+1}\). Thus their \(\Theta_{n,0}(f,\omega^i)\) agrees with \(\Theta_{n+1,i}\) up to a unit.

Put \(\Lambda=\Zp[[T]]\), \(\Omega_n=(1+T)^{p^n}-1\). The signed series belong initially to \(\Lambda[1/p]\). The first row of the finite matrix relation in \cite[Theorem~3.5 and Corollary~3.6]{GLc} gives, absorbing the period unit in the row,
\[
 \Theta_{n+1,i}\equiv (c_{n1},c_{n2})
       \binom{L_i^\sharp}{L_i^\flat}
                     \pmod{\Omega_n\Lambda[1/p]}\qquad(n\ge1).
\]
Here the row is that of \(C_{n,f}\). To pass from the polynomial approximants in that corollary to the signed series, use the kernel defining \(h_n\) in equation~(10) of \cite{GLc}. Multiplication by \(C_{n,f}\) preserves their image modulo \(\omega_{n,k-1}\), which contains the factor \(\Omega_n\) in its product. The entries are integral by \cite[Lemma~2.7]{GLc}. By \cite[Remark~4.1 and Lemma~4.2]{GLc}, modulo \(p\) the row has just one nonzero entry, in column one for even \(n\) and column two for odd \(n\). This entry is \(T^{3q_n}\) times a unit. Indeed each twisted cyclotomic factor of index \(j\) reduces up to a unit to \(T^{(p-1)p^{j-1}}\), and each selected index occurs three times.

Choose the smallest integer \(d\ge0\) making both \(p^d L_i^\bullet\) integral. After multiplication by \(p^d\) the equality holds in \(\Lambda/(\Omega_n)\), since this quotient is free over \(\Zp\). If \(d>0\), one scaled series has nonzero reduction. For \(n\) of its parity with \(P_n\) greater than the order of this reduction, the right side is nonzero modulo \((p,\Omega_n)\) while the left side is zero. Thus \(d=0\). Now compare the orders in this same reduction with \eqref{eq:limits} and let \(P_n\) tend to infinity along each parity. This proves the two order identities. The initial coefficients computed above give the stated invariants.
\end{proof}

\section{A determinant at level eight}\label{sec:det}
The height estimates of \cite{PG19} for the level-eight pair motivate the comparison below. We restate the exact precision needed so that the finite tests can be checked without assumptions on higher layers.
The two truncations give a determinant in a quadratic algebra. We compare this determinant with the ordinary measure and study how the comparison changes with the height.

\subsection{The inputs and the precision assumptions}
Fix \(N=8\), \(p\ge5\), \(A=a_p(8)\), and put
\[
 h_n=\frac{\binom{2n}n^4}{256^n},\qquad
 e_n=\frac{A_nP_n}{4^n},\qquad
 H_s=\sum_{0\le n<p^s} h_n,\qquad E_s=\sum_{0\le n<p^s} e_n .
\]
Here \(A_0=1,A_1=4,P_0=1,P_1=3\), and for \(n\ge1\),
\[
 \begin{aligned}
 (n+1)^3 A_{n+1}&=(2n+1)(12n(n+1)+4)A_n-16n^3 A_{n-1},\\
 (n+1)P_{n+1}&=3(2n+1)P_n-nP_{n-1}.
 \end{aligned}
\]
The first sum is the truncation of the hypergeometric series with four upper parameters \(1/2\) and three lower parameters \(1\) at argument \(1\). Kilbourn \cite{Ki} proved \(H_1\equiv A\bmod p^3\). The second sum uses the sequence in \cite[\S9.9]{Be} and the Legendre polynomial at \(3\).

Write \(D=H-E\), set \(H_{-1}=E_{-1}=0\), and put
\(\delta_s(X)=X_s-AX_{s-1}+p^3 X_{s-2}\) for \(s\ge1\). For depth \(2\le l\le\infty\) we use the following explicit hypotheses on \(H,E\), or on any integral inputs with the same initial terms \(H_0=E_0=1\).
\begin{equation}\label{eq:cuts}
 \begin{aligned}
 \delta_s(X)&\in p^{4s-1}\Zp &&(X=H,E,\ 1\le s\le l),\\
 D_1&\in p^5\Zp,\qquad
 \delta_s(D)\in p^{4s}\Zp &&(2\le s\le l).
 \end{aligned}
\end{equation}
At \(l=\infty\) each index is finite. The table below verifies \eqref{eq:cuts} with \(l=2\) directly. We make no assumption on further layers in those computations. Define in \(\F_p\)
\begin{equation}\label{eq:digits}
 d=\frac{D_1}{p^5}\bmod p,\qquad
 u=\frac{\delta_2(D)}{p^8}\bmod p,\qquad
 \mathcal E_p=\frac{\Delta_2}{p^8}\bmod p,\qquad
 \Delta_s=H_s E_{s-1}-E_s H_{s-1}.
\end{equation}
The next proposition justifies the third reduction. We call \(p\) exceptional for the pair if \(\mathcal E_p=0\).

\subsection{A quadratic algebra over the trace line}
Use the restricted series, or polynomials for finite \(l\),
\[
 N_X(x)=1+\sum_{s=1}^{l}\frac{\delta_s(X)}{p^{3s}}x^s,\qquad
 G(x)=\frac{N_H(x)-N_E(x)}{p^2}.
\]
Keep their coefficients fixed at the original \(A\). For an indeterminate \(Y\), let \(R_Y\) be the free quadratic algebra on \(1,-x\) with \(x^2-Yx+p^3=0\), over \(\Zp\langle Y\rangle\). Here angle brackets denote restricted series, whose coefficients tend to zero \(p\)-adically. Write \(z_X\) for the image of \(N_X\). We take the quotient by the span of \(z_H,z_E\) over the base ring. Denote its specialization at \(Y=A\) by \(C_{p,l}\). For \(l=\infty\) this is the congruence module of \cite{PG19}. We keep the index \(l\) because its finite approximations can give different first digits for a lifted root.

\begin{proposition}\label{prop:bezout}
Under \eqref{eq:cuts} this quotient is cyclic with zeroth Fitting ideal \((p^2 B_l(Y))\), where
\begin{equation}\label{eq:bezout}
 B_l(Y)=\frac{G(x)N_E(y)-G(y)N_E(x)}{x-y},
 \qquad x+y=Y,\quad xy=p^3 .
\end{equation}
One has \(B_l(Y)\equiv d+uY\bmod p\), and
\[
 B_s(A)=\Delta_s/p^{3s+2},\qquad
 B_l(A)\equiv B_s(A)\pmod{p^{s-1}}\qquad(2\le s\le l,\ s<\infty).
\]
In particular \(\mathcal E_p=d+Au\), and exceptionality is equivalent to the existence of a quotient of \(C_{p,l}\) isomorphic to \(\Z/p^3\Z\).
\end{proposition}
\begin{proof}
The positive-degree coefficients in \(N_X,G\) have valuations at least \(s-1,\max(0,s-2)\), respectively. For \(i>j\), the divided difference of \(x^iy^j-x^jy^i\) is \(p^{3j}S_{i-j-1}(Y)\), where
\(S_0=1,\ S_1=Y,\ S_{a+2}=Y S_{a+1}-p^3 S_a\).
Thus division takes place before specialization, and the sum converges in the restricted ring. In the basis \(1,-x\) the first coordinate of each \(z_X\) is \(1\bmod p^3\). Eliminating that coordinate gives a cyclic quotient presented by the determinant, which is \(p^2B_l(Y)\) by taking the two linear remainders in \eqref{eq:bezout}.

At \(l=2\), write \(G=g_1x+g_2x^2,\ N_E=1+n_1x+n_2x^2\). Then
\begin{equation}\label{eq:b2}
 B_2(Y)=g_1+g_2Y+p^3(g_2n_1-g_1n_2).
\end{equation}
Terms beyond depth \(s\ge2\) change \(B_s\) by a multiple of \(p^{s-1}\), giving the reduction. To evaluate at \(A\), set
\(M=\left(\begin{smallmatrix} A&-p^3\\1&0\end{smallmatrix}\right)\).
Multiplication by \(x\) has matrix \(p^3M^{-1}\). Indeed, if \(v_s=(X_s,X_{s-1})^{\rm t}\), then
\[
 M^{-s}v_s-M^{1-s}v_{s-1}
   =\frac{\delta_s(X)}{p^{3s}}(p^3 M^{-1})^s\binom10 .
\]
Summing the increments of \(M^{-s}(X_s,X_{s-1})^{\rm t}\) gives the coordinates of the depth-\(s\) image of \(N_X\). Taking determinants gives the exact equality and hence the quotient criterion.
\end{proof}

\subsection{An ordinary change of variable}
The trivial tame branch supplies a coordinate at the actual trace. This produces an explicit deformation of the presentation. It also indicates which part of the answer has to come from the cuts themselves.

Let \(p\nmid A\), let \(\alpha\) be the unit root, and set \(\Lambda=\Zp[[T]]\). Summing \eqref{eq:mass} at \(r=1\) gives
\begin{equation}\label{eq:eulerbranch}
 F_0(0)=\alpha^{-1}\left(A-1-p^2-(p-1)p^2/\alpha\right)
       =(1-\alpha^{-1})(1-p^2\alpha^{-1}).
\end{equation}
Put \(J(b)=(1-b)(1-p^2b)\). There is a unique \(b(T)\in\Lambda\) with \(b(0)=\alpha^{-1}\) and \(J(b(T))=F_0(T)\), by recursive solution with unit derivative. Define
\[
 \mathcal A(T)=b(T)^{-1}+p^3 b(T),\qquad
 \mathcal L_l(T)=B_l(\mathcal A(T)).
\]
Then \(\mathcal A(0)=A\), and modulo \(p\) one has \(\mathcal A(T)=(1-F_0(T))^{-1}\).

\begin{theorem}\label{thm:change}
Assume \eqref{eq:cuts} and \(p\nmid A\). Base change along \(Y\mapsto\mathcal A(T)\) presents a cyclic module \(\Lambda/(p^2\mathcal L_l)\) specializing at \(T=0\) to \(C_{p,l}\). Its normalized generator satisfies
\begin{equation}\label{eq:generator}
 \overline{\mathcal L}_l=d+\frac{u}{1-\overline F_0}.
\end{equation}
In particular it is a unit away from the exceptional primes. Suppose \(p\) is exceptional and \(u\ne0\). Then \(B_l\) has a unique zero \(\tau\in\Zp\), and \(\tau\equiv A\bmod p\). If \(\beta\) is the unit root of \(x^2-\tau x+p^3\), one has an equality of ideals
\[
            (\mathcal L_l)=(F_0(T)-J(\beta^{-1})).
\]
If \(j=\operatorname{ord}_T(\overline F_0(T)-\overline F_0(0))<\infty\), then \((\mu,\lambda)(\mathcal L_l)=(0,j)\).
For \(j=1\) there is a unique zero \(\rho_l\in p\Zp\) and
\begin{equation}\label{eq:rho}
 C_{p,l}\simeq\Zp/(p^2\rho_l),\qquad
 \frac{\rho_l}{p}\equiv
       -\frac{B_l(A)/p}{u A^2 F_0'(0)}\pmod p .
\end{equation}
\end{theorem}
\begin{proof}
Restricted series can be evaluated in the \(p\)-adically complete ring \(\Lambda\). Apply Proposition~\ref{prop:bezout} and reduce to obtain \eqref{eq:generator}. If \(u\ne0\), the restricted series \(B_l\) has derivative \(u\bmod p\). The unique simple root of its reduction lifts, and dividing by \(Y-\tau\) leaves a unit congruent to \(u\bmod p\). In the exceptional ordinary case \(\tau\) is a unit. The difference \(\mathcal A(T)-\tau\) is \(b(T)-\beta^{-1}\) times the unit \(p^3-\beta/b(T)\). The divided difference of \(J\) is also a unit. This proves the ideal equality and the statement on the invariants. For \(j=1\) preparation gives a unit times \(T-\rho_l\). Evaluate at zero and then expand at \(\rho_l\) modulo \(p^2\), using \(\mathcal L_l'(0)\equiv uA^2F_0'(0)\bmod p\).
\end{proof}

When \(j=1\), every primitive \(p^a\)-th root of unity \(\zeta\), \(a\ge1\), gives \(v_p(\mathcal L_l(\zeta-1))=1/\varphi(p^a)\), since \(v_p(\rho_l)\ge1\). The shift \(J(\beta^{-1})\) depends on the determinant. In fact the change of variable would work with any integral series having the same constant term as \(F_0\). It gives no independent interpolation formula for \(C_{p,l}\) through twists.

There is also a rigidity constraint. If a sequence \(X\) starting at \(X_0=1\) satisfies the first line of \eqref{eq:cuts} at every height, it determines \(A\) uniquely. Indeed \(M^{-s}(X_s,X_{s-1})^{\rm t}\) is primitive by the proof of Proposition~\ref{prop:bezout}. Since \(p^{3s}M^{-s}\) is integral, the two entries of \((X_s,X_{s-1})\) cannot both be divisible by \(p^{3s+1}\). Two distinct traces \(A,A'\) would give \(v_p(X_s)\ge4(s+1)-1-v_p(A-A')\) by subtraction, contradicting this bound for large \(s\). Thus the change in the quadratic relation keeps the numerator coefficients fixed and does not vary the Hecke recurrence of the same cuts.

\begin{corollary}\label{cor:contactlift}
Assume \eqref{eq:cuts} to infinite depth, \(p\nmid A\), \(\mathcal E_p=0\), \(u\ne0\) and \(c=F_0'(0)\bmod p\ne0\). Write \(g_j=\delta_j(D)/p^{3j+2}\). The zeros in \eqref{eq:rho} satisfy, for all \(s\ge2\),
\[
 \rho_\infty-\rho_s
       \equiv -\frac{g_{s+1}A^{s-2}}{u c}\pmod{p^s},
 \qquad \rho_\infty\equiv\rho_s\pmod{p^{s-1}} .
\]
Any unit lifts of \(u,c\) give the same residue.
\end{corollary}
\begin{proof}
The first omitted term in \(N_E\) belongs to \(p^s\Zp\langle x\rangle\). In \(G\) only \(g_{s+1}x^{s+1}\) can contribute modulo \(p^s\), and \(p^{s-1}\mid g_{s+1}\). Its product with every positive-degree term of \(N_E\) contributes a factor \(xy=p^3\) in \eqref{eq:bezout}. Hence
\(B_\infty(Y)-B_s(Y)\equiv g_{s+1}Y^s\bmod p^s\).
At \(T=\rho_s\) the trace reduces to \(A\). The divided difference of \(\mathcal L_\infty\) at the two zeros, interpreted as its derivative if they coincide, is \(u A^2 c\bmod p\). Dividing by this unit gives both assertions.
\end{proof}

\subsection{Finite checks}
The computations use only the first two truncations. In Table~\ref{tab:test} we write \(c=F_0'(0)\bmod p\) and \(b_2=\lfloor (B_2(A)\bmod p^2)/p\rfloor\), with the least nonnegative representative. The column headed \(\rho_2/p\) uses \eqref{eq:rho} modulo \(p\) where applicable. The hypotheses leave that column undetermined at higher layers, since \(B_l-B_2\) is only known to be divisible by \(p\) under \eqref{eq:cuts}.

\begin{proposition}\label{prop:diagnostic}
For each row of Table~\ref{tab:test}, \eqref{eq:cuts} holds at \(l=2\). The displayed digits and the complete set of nonunit even branches of the ordinary measure are as indicated. At each exceptional row \(C_{p,2}\simeq\Z/p^3\Z\), and the normalized generator \(\mathcal L_2\) has invariants \((0,1)\).
\end{proposition}

\begin{table}[ht]
\centering
\caption{Level eight. Two truncations and the ordinary branch constants.}\label{tab:test}
\begin{tabular}{rrrrrrrrr}\toprule
\(p\)&\(A\)&\(d\)&\(u\)&\(\mathcal E_p\)&\(c\)&\(b_2\)&\(\rho_2/p\)&\(\{i:c_i=0\}\)\\\midrule
5&\(-2\)&3&4&0&4&3&3&\(\varnothing\)\\
7&24&4&5&5&6&2&--&\(\{4\}\)\\
31&\(-160\)&9&8&0&4&3&16&\(\{16\}\)\\
53&\(-242\)&43&35&0&25&9&18&\(\varnothing\)\\
61&550&6&6&12&49&34&--&\(\{0,2\}\)\\
67&188&15&63&0&55&43&45&\(\varnothing\)\\
197&1086&58&95&0&17&180&72&\(\varnothing\)\\
577&23234&73&318&0&560&540&232&\(\{88,490\}\)\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}
All eight \(a_p\) follow by multiplication of the eta product and are units at the corresponding prime. For the last column compute the \(c_i\) of \eqref{eq:tame} from the edge coordinates, pairing the two signs of the numerator. Since \(e=0\), the reduction of \(F_i(0)\) is \(c_i/a_p\). At seven and thirty-one the indicated vanishing is forced by \eqref{eq:tame} at the self-paired index. At sixty-one the first two constants vanish since \(550\equiv1\bmod61\).

The derivative \(c\) follows from \eqref{eq:two}. For the truncations work modulo \(p^{10}\). The two recurrences need at most \(3(p-1)\) and \(p-1\) extra digits respectively, since the computed indices below \(p^2\) contain exactly \(p-1\) multiples of \(p\) and no multiples of \(p^2\). At each such index remove the indicated power of \(p\) before dividing by a unit. The central binomial factor divided by \(4^n\) has successive ratio \((2n-1)/(2n)\), for which one keeps the valuation and unit separately. The four residues so obtained and the full vectors \((c_i)_i\) are given in the certificate of Section~\ref{sec:code}. The recurrence computation checks \eqref{eq:cuts} at depth two and evaluates \eqref{eq:b2} before extracting the digits. The last assertions follow from Proposition~\ref{prop:bezout} and Theorem~\ref{thm:change} since \(u,c,b_2\) are nonzero at the exceptional rows.
\end{proof}

In particular at \(5,53,67,197\), every \(F_i\) is a unit power series, so its value at every argument of positive valuation is a unit. Thus \(\mathcal E_p\) cannot in general agree modulo \(p\), up to a unit factor, with any one such evaluation, even allowing the branch and argument to depend on \(p\). This includes finite order twists and analytic weights in the same even components. The test leaves open relationships involving derivatives, linear combinations or a different normalization. It gives no infinitude conclusion for the primes where the digit vanishes.

\paragraph{Comparison with the limiting zero.}
The height-three certificate in \cite{PG19} gives \(r_3=\Delta_3/p^{12}\bmod p\) for the six exceptional rows of Table~\ref{tab:test}. With these additional inputs the distinction between depth two and the limit is explicit.
\[
\begin{array}{r|rrrrrr}
p&5&31&53&67&197&577\\\hline
r_3&3&27&43&48&69&497\\
\rho_2/p\bmod p&3&16&18&45&72&232\\
\rho_\infty/p\bmod p&3&20&33&44&67&564
\end{array}
\]
Indeed Corollary~\ref{cor:contactlift} gives \(\rho_\infty\equiv\rho_3\bmod p^2\), and the last row is \(-r_3/(u A^2 c)\bmod p\) by \eqref{eq:rho}. This calculation uses the height-three values from \cite{PG19}, independently of the depth-two computations here.

\begin{corollary}\label{cor:extraordinary}
The two nonunit branches at \(577\) both have \((\mu,\lambda)=(0,1)\). Their simple zeros are congruent to \(41p,538p\bmod p^2\) in the order \(88,490\). At \(31\) the branch \(16\) has \((\mu,\lambda)=(0,3)\). Its three zeros are \(p\) and the two roots of an Eisenstein quadratic over \(\Zp\).
\end{corollary}
\begin{proof}
For each nonunit branch in Table~\ref{tab:test} the following rows give the index \(j\) and value \(c_{ij}\) of the first nonzero reduced coefficient, then the valuation \(v\) and leading digit \(u\) of \(F_i(0)\).
\[
\begin{array}{rr|rrrr}
p&i&j&c_{ij}&v&u\\\hline
7&4&1&6&1&1\\
31&16&3&30&2&22\\
61&0&1&49&1&9\\
61&2&1&29&1&40\\
577&88&1&96&1&103\\
577&490&1&260&1&331
\end{array}
\]
To reproduce these numbers, \eqref{eq:two} works unchanged for \(j<p\), since \(j!\) is a unit. For the constants use \eqref{eq:mass} and \(\omega(a)\equiv a^{p^2}\bmod p^3\). For \(i\ne0\) the correction term sums to zero, and \(a_p^{-1}\equiv\alpha^{-1}\bmod p^3\). For \(i=0\) only precision \(p^2\) is used. Thus these checks require only symbols of denominators \(p,p^2\). At \(577\) the zero divided by \(p\) is congruent to \(-u/c_{i1}\bmod p\), proving the first claim. At \(31\), Lemma~\ref{lem:fe} gives a zero at \(T=p\) by the same sign as at seven. The distinguished cubic has constant coefficient of valuation two. Dividing by \(T-p\) leaves a distinguished quadratic whose constant coefficient has valuation one, as claimed.
\end{proof}

\section{What the height congruences determine as the prime varies}\label{sec:crt}
The preceding construction concerns one prime. We now ask whether height estimates and modular symbols can force infinitely many exceptional primes. A simultaneous interpolation result shows that this approach needs additional hypotheses. The result keeps the complete symbol, all the coefficients \(h_n\), an arbitrary initial segment of \(e_n\), and even congruences at lengths \(mp^s\). The elementary prime-power construction in \cite{PG19} prescribes residual digits for abstract sequences. Here the perturbation changes only one input, controls its denominators and size, and prescribes the full \(p\)-adic value of the limiting determinant.

For a sequence \(e_n\) write \(E(n)=\sum_{k<n}e_k\), so \(E_s=E(p^s)\). The following assertion concerns the information contained in \eqref{eq:cuts}. All infinite-depth conclusions are conditional on the corresponding estimates for the initial pair. We use the explicit expression for \(e_n\) only to retain the stated denominators and positivity of the perturbed coefficients.

\begin{theorem}\label{thm:crt}
Fix a sufficiently large integer \(K\), and a set \(\mathcal P\) of primes \(p>K\) at which \eqref{eq:cuts} holds at infinite depth. At each such prime independently prescribe \(d'_p,u'_p\in\F_p\) and \(b_p\in\Zp\) with
\[
                  b_p\equiv d'_p+a_p(8)u'_p\pmod p.
\]
There is one sequence of positive rational numbers \(e'_n\), agreeing with \(e_n\) for \(n<K\), such that \(4^n e'_n\in\Z\) and
\[
                e'_n-e_n=O((n+1)^9\,4^{-n}).
\]
For \((h_n,e'_n)\), the bounds \eqref{eq:cuts} continue to hold wherever they held before, and
\[
  d=d'_p,\qquad u=u'_p,\qquad B_\infty(a_p(8))=b_p
                       \quad(p\in\mathcal P).
\]
Moreover, for every \(p\ge5,\ m,s\ge1\), replacing \(E(mp^s)\) by \(E'(mp^s)\) leaves its three-term error unchanged modulo \(p^{4s-1}\), with the term of index \(-1\) taken to be zero. If only the two residual digits are prescribed, the assertion about them needs only \eqref{eq:cuts} at depth two.
\end{theorem}

\begin{proof}
Write the perturbation of the partial sum as \(P(n)=E'(n)-E(n)\), with \(P(0)=P(1)=0\). At a fixed prime use \(P_j^*=P(p^j)\) and \(P_{-1}^*=0\). We shall impose
\begin{equation}\label{eq:pert}
 P_1^*\in p^5\Zp,\qquad
 \delta_j(P^*)\in p^{4j}\Zp\quad(j\ge2).
\end{equation}
By bilinearity and alternation of the determinant in \eqref{eq:bezout}, the decrease of \(B_\infty(A)\) on adding \(P^*\) to \(E\) is exactly
\begin{equation}\label{eq:linear}
 \sum_{j\ge1}\frac{\delta_j(P^*)}{p^{3j+2}}L_j,\qquad
 L_j=\frac{x^j N_H(y)-y^j N_H(x)}{x-y},
 \qquad x+y=A,\quad xy=p^3 .
\end{equation}
This is linear in the perturbation because \(H\) is fixed. In particular \(L_1\equiv1\), \(L_2\equiv A\bmod p\).

We give a valuation estimate valid even at a nonordinary prime. Put \(r=\min(2v_p(A),3)\). Then
\begin{equation}\label{eq:Lval}
       v_p(L_j)\ge (j-1)r/2,\qquad v_p(L_{2k+1})=kr .
\end{equation}
Indeed the constant term of \(N_H\) contributes
\[
 S_{j-1}(A)=
 \sum_{t=0}^{\lfloor(j-1)/2\rfloor}
        \binom{j-1-t}{t}(-p^3)^t A^{j-1-2t}.
\]
For \(j=2k+1\) the unique term of smallest valuation occurs at \(t=0\) if \(v_p(A)\le1\), and at \(t=k\) otherwise. For any \(j\), a term of degree \(i>0\), \(i\ne j\), in \(N_H\) contributes valuation at least
\[
 i-1+3\min(i,j)+(|j-i|-1)r/2>(j-1)r/2,
\]
using \(r\le3\). The degree \(i=j\) contributes zero. This proves \eqref{eq:Lval}.

We specify one residue at each successive pure power of \(p\in\mathcal P\). Set \(a=B_\infty(A)-b_p\), and choose an integer \(c_2\equiv u-u'_p\bmod p\). Prescribe
\[
 P_1^*/p^5\equiv (a-c_2 L_2)/L_1\pmod {p^{1+r}},\qquad
 \delta_2(P^*)/p^8\equiv c_2\pmod {p^{1+r}} .
\]
The first residue modulo \(p\) is \(d-d'_p\) by compatibility. Thus the digits are correct and the first two terms of \eqref{eq:linear} give \(a\bmod p^{1+r}\).

For odd \(j\ge3\), put \(w_j=j-2+(j-1)r/2\), so \(w_3=1+r\) and \(w_{j+2}-w_j=2+r\). Suppose the partial sum through \(j-1\) agrees with \(a\) modulo \(p^{w_j}\). The multiplier of \(\delta_j(P^*)/p^{4j}\) in \eqref{eq:linear} has valuation exactly \(w_j\). We can therefore prescribe this quotient modulo \(p^{2+r}\) to make the sum agree modulo \(p^{w_{j+2}}\). For the intervening even index \(j+1\), impose
\(\delta_{j+1}(P^*)\equiv0\bmod p^{4(j+1)+2+r}\).
By \eqref{eq:Lval} it preserves the last precision. This induction gives equality in \eqref{eq:linear} with target \(a\). For the assertion at depth two alone, simply prescribe the two quotients modulo \(p\) as \(d-d'_p,u-u'_p\).

It remains to realize the choices simultaneously by rational numbers. Work in increasing order of \(n\), taking \(P(n)=t_n/4^{n-1}\) for \(n\ge1\). Set \(t_n=0\) for \(n\le K\). At each \(p^j\Vert n,\ p\ge5\), use the preceding prescription if \(n=p^j,\ p\in\mathcal P\). In all other cases impose
\begin{equation}\label{eq:crt}
 P(n)-a_p(8)P(n/p)+p^3P(n/p^2)\equiv0\bmod p^{4j},
\end{equation}
omitting the last term when \(j=1\), and using modulus \(p^5\) when \(n=p\). Only previously chosen values occur on the right. Each modulus divides \(p^{9j}\), and \(4\) is invertible at the indicated primes. The Chinese remainder theorem allows \(|t_n|\le n^9\). This gives \eqref{eq:pert} at every prime. For \(n=mp^s\) one has \(j\ge s\). If \(s=1<j\), omission of the last term affects the error by a multiple of \(p^3\), as required.

Finally put \(e'_n=e_n+P(n+1)-P(n)\). This gives the required size bound and denominator, since by \cite[\S9.9]{Be} and the binomial formula for the Legendre polynomial,
\[
 A_n=\sum_{k=0}^n\binom nk^2\binom{2k}n^2,\qquad
 P_n=\sum_{k=0}^n\binom nk^2 2^k.
\]
In particular \(A_n\ge\binom{2n}n^2\ge4^n\) and \(P_n\ge1\), so \(e_n\ge1\). Taking \(K\) large enough ensures positivity.
\end{proof}

For example, on \(\mathcal P\) one may take \(u'_p=1\) everywhere and choose \(b_p=0\) on an arbitrary subset, \(b_p=1\) elsewhere. Set \(d'_p=b_p-a_p(8)\bmod p\). Even the complete ordinary and signed measures are unchanged, since the modular form and its normalized symbols are fixed. The difference of the two generating series for \(e'_n,e_n\) is holomorphic on \(|z|<4\). The construction does not preserve the coefficient recurrences defining \(A_n,P_n\). Consequently it gives an obstruction to deducing a distribution law from the height bounds and the modular data alone. It supplies no counterexample for the specified Legendre product.

\subsection{Analytic rigidity at the denominator radius}
An opposite conclusion holds if the difference of the generating series continues across even one point of its boundary. At a single multiplier this determines the limiting module. Using all multipliers determines every coefficient. The set of primes may be arbitrarily sparse.

\begin{theorem}\label{thm:rigidity}
Let \(b\) be a positive integer, \(b^n v_n\in\Z\), and let \(V(z)=\sum_{n\ge0}v_nz^n\) be holomorphic on \(|z|<b\) and continuable through a point of \(|z|=b\). Put \(P(n)=\sum_{k<n}v_k\). For a fixed \(m\ge1\), suppose that at infinitely many primes \(p\) and all \(s\ge2\),
\begin{equation}\label{eq:rigid}
 P(mp^s)-a_p(8)P(mp^{s-1})+p^3 P(mp^{s-2})\in p^{4s-1}\Zp .
\end{equation}
Then \(P(m)=0\) and at all sufficiently large primes in that set
\[
             P(mp^s)\in p^{4s}\Zp\qquad(s\ge1).
\]
For \(m=1\) this implies that replacing \(e_n\) by \(e_n+v_n\) leaves \(C_{p,\infty}\) and \(B_\infty(A)\) unchanged at those primes whenever both pairs satisfy \eqref{eq:cuts} at infinite depth. If the hypothesis holds for each \(m\) on a possibly different infinite set of primes, then \(V=0\).
\end{theorem}
\begin{proof}
By the P\'olya--Carlson theorem in the form of \cite[Theorem~1.1]{BGNS}, \(V(bz)\) is rational with poles at roots of unity. The generating function of \(P(n)\) is \(zV(z)/(1-z)\). Choosing a common multiple \(M\) of the orders of those roots and expanding the rational function gives, for all sufficiently large \(n\),
\[
       P(n)=c+b^{-n}Q_{n\bmod M}(n),\qquad c\in\Q,\quad Q_i\in\Q[X].
\]
If \(b=1\) take \(c=0\). The coefficients are rational by interpolation on each residue class after removing the simple pole at \(1\) when \(b>1\), if present.

Take any sufficiently large prime in the given set, avoiding \(bM\) and the denominators. Let \(h\) be the order of \(p\bmod M\), with \(h=1\) for \(M=1\), and write \(b=\omega(b)\langle b\rangle\). For \(i\bmod h\), let \(r_i=mp^i\bmod M\), using any nonnegative representative, and define
\[
 f_i(Z)=c+\omega(b)^{-m}\exp(-m Z\log_p\langle b\rangle)\,Q_{r_i}(m Z)
       \in\Zp\langle Z\rangle .
\]
We have \(P(mp^s)=f_i(p^s)\) for \(s\ge1,\ s\equiv i\bmod h\), since \(\omega(b)^{p^s}=\omega(b)\). Thus \eqref{eq:rigid} bounds
\[
           f_i(p^2 Z)-A f_{i-1}(p Z)+p^3 f_{i-2}(Z)
\]
at \(Z=p^{s-2}\) along the progression \(s\equiv i\bmod h\), \(s\ge3\). If the first nonzero coefficient had index \(k<4\), the valuation would be \(k(s-2)+O(1)\), contrary to the bound. Hence for each \(0\le k<4\), the coefficients \(c_i=[Z^k]f_i\) satisfy the cyclic system
\[
                   p^{2k}c_i-Ap^k c_{i-1}+p^3 c_{i-2}=0 .
\]
Its matrix has rational entries. Singularity in characteristic zero would give a complex \(h\)-th root of unity \(\xi\) with \((p^k\xi)^2-Ap^k\xi+p^3=0\), by diagonalizing the cyclic shift. Both roots of the Hecke polynomial have complex modulus \(p^{3/2}\) by Deligne's bound \cite[Th\'eor\`eme~8.2]{De}. This excludes every integral \(k\). All \(c_i\) vanish.

It follows that \(P(mp^s)\in p^{4s}\Zp\) for \(s\ge1\). Substitution into \eqref{eq:rigid} at \(s=2\) gives \(P(m)\in p\Zp\). The fixed rational number \(P(m)\) therefore vanishes. For \(m=1\) apply the matrix \(M_0=\left(\begin{smallmatrix} A&-p^3\\1&0\end{smallmatrix}\right)\) from Proposition~\ref{prop:bezout}. Since \(p^{3s}M_0^{-s}\) is integral,
\[
      M_0^{-s}\binom{P(p^s)}{P(p^{s-1})}\ \longrightarrow\ 0.
\]
This is exactly the change of the limiting column for \(E\). Both the module and the oriented determinant at the actual trace remain unchanged. Finally \(P(m)=0\) for every \(m\) implies \(V=0\).
\end{proof}

The distinction between a single multiplier and all multipliers is necessary. For example \(P(n)=4^{1-n}n^9(n-1)\), \(v_n=P(n+1)-P(n)\) gives \(4^n v_n\in\Z\) and a rational generating series. At \(m=1\) it satisfies \eqref{eq:rigid} for all odd primes, even with \(p^{4s}\) on the right. This follows from \(P(1)=0\) and \(9(s-2)+3\ge4s\) for \(s\ge3\). Yet \(P(2)\ne0\).

For \(v_n=e'_n-e_n\) from Theorem~\ref{thm:crt} every nonzero perturbation has natural boundary exactly \(|z|=4\), by Theorem~\ref{thm:rigidity}. In particular the perturbed generating series cannot be D-finite. Indeed the original one is D-finite by the recurrences and closure under coefficientwise products (tensor the two recurrence systems over \(\Q(n)\)). The difference of two D-finite series satisfies a linear differential equation with polynomial coefficients and can have only finitely many finite singular points. Thus, already at \(m=1\), a D-finite competitor with the same denominator and this radius of approximation cannot change the exceptional set at infinitely many primes satisfying the height assumptions.

\section{Code and reproducibility}\label{sec:code}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935164}{10.5281/zenodo.25935164}. The archive README lists the scripts and gives the commands for reproducing the checks.

Run \texttt{python verify.py} with Python 3.10 or later and assertions enabled. The standard library suffices. The eleven CSV files are written alongside the script.

Rational elimination gives the 42 rows in \texttt{symbols.csv}. The program checks every equation by substitution. The 84 Schreier generators of \(G\) with their triples are in \texttt{generators.csv}. The increment tests use \(720,288,768,1296\) cases, respectively. The file \texttt{samples.csv} includes the witnesses of Table~\ref{tab:small} and denominators up to \(61\).

A second Schreier calculation for \(G/H\) gives generators of \(H\). The program computes both contents directly and records primitive coordinates in \texttt{classes.csv}. For each base cusp the lifts correspond to the cosets of the subgroup generated by the image of \(t_x\) in \(G/H\). If that image has order \(r\), conjugate \(t_x^r\) by a coset representative. The file \texttt{cusps.csv} gives these stabilizers, widths and minor gcds. The script also enumerates the invariant vectors of Proposition~\ref{prop:diamond}. The file \texttt{branches.csv} gives both coefficients of \eqref{eq:two}. We check the constant terms at two depths, additivity after normalization modulo \(p\), and the first digits of the five zeros.

A separate check of the arithmetic bound uses finite groups only. For each \(2\le N\le128\) and prime power \(\ell^b\mid c_N\), the script tries to extend a crossed homomorphism along a chain of cyclic quotients of subgroups of \(D\). If adjoining \(g\) to the current subgroup first returns to it at \(g^t\), the trial value \(u\) must satisfy the commutativity equations in \eqref{eq:cross} and
\(\phi(g^t)=\sum_{i=0}^{t-1}\chi_2(g)^i u\).
These relations suffice by the presentation of the enlarged abelian group. The search stops at the first cocycle with generating values or exhausts the possible assignments. The largest modulus obtained in this way is compared with \(M_N\) and recorded in \texttt{diamonds.csv}. This tests the finite-group part of Theorem~\ref{thm:arith} separately from its lifting argument.

The file \texttt{witnesses.csv} checks the matrices of Lemma~\ref{lem:fixedh} for every admissible odd denominator through \(249\). For \texttt{nonordinary.csv} the program forms the group ring directly from the symbols, then substitutes \(1+T\) for its generator by the binomial transform in base \(p\). It verifies \eqref{eq:block} coefficient by coefficient for all even indices through \(r=4,5,3\) for \((N,p)=(8,11),(9,5),(9,11)\), respectively. An entry \(-1\) would denote zero reduction. Finally \texttt{cut\_tests.csv} provides the eight checks of Proposition~\ref{prop:diagnostic}. It records \(H_1,E_1,H_2,E_2\) modulo \(p^{10}\), the determinant digit, all the even-index moments in increasing order and the checks in Corollary~\ref{cor:extraordinary}. All eight determinants are recomputed from the recurrences. The file \texttt{contact.csv} gives the two normalized errors \(d,u\), the slope \(c\), the next determinant digit \(b_2\) and, where defined, the first digit of \(\rho_2/p\). The script also evaluates \eqref{eq:b2} modulo \(p^2\) after substituting the proposed zero into the change of variable. To reproduce the limiting comparison, take the \(r_3\) column of the height-three certificate in \cite{PG19} and divide its negative by \(u A^2 c\) in \(\F_p\), with \(A\) from \texttt{cut\_tests.csv} and \(u,c\) from \texttt{contact.csv}.

An independent finite test of \eqref{eq:linear} uses test pairs \((p,A)=(5,-2),(11,-44),(7,0)\), giving all three values of \(r\). Starting with a polynomial \(N_H\) of degree six, the script computes the \(L_j\) in the quadratic algebra, fills the odd blocks through \(j=13\) and checks the result against the determinant of two recursively computed columns. These tests concern the interpolation argument alone.

\section*{Provenance}
AI assistance was used for mathematical exploration, drafting and computation. The certificates verify the finite lattice and coefficient calculations.

\section{Open questions}
The results suggest three separate problems.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=8mm]
\item Which eigenclasses at higher level attain the bound of Theorem~\ref{thm:arith}? The realization by partial symbols does not guarantee an eigenclass.
\item At a nonordinary prime, can the initial orders of the interior branches be computed uniformly from the residual Hecke eigensymbol? The endpoint computation uses two unit moments that do not control these indices.
\item Are infinitely many primes exceptional for the specific pair \(h_n,e_n\) in Section~\ref{sec:det}? Can the shift in Theorem~\ref{thm:change} be determined independently of the two truncations? Theorems~\ref{thm:crt} and~\ref{thm:rigidity} distinguish what follows from the height bounds from the constraints of the differential equations. Neither gives a distribution law for the original pair.
\end{enumerate}

\end{document}